\documentclass[11pt,a4paper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Jet Separation and Low-Rank Congruences for Kronecker Powers}
\newcommand{\VersionDate}{31 December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries \PaperTitle}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace \VersionDate}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\allowdisplaybreaks[1]

\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Inv}{\mathcal M}
\newcommand{\pow}[1]{{#1}^{\otimes N}}
\newcommand{\HT}{\mathcal H_T}
\newcommand{\ind}{\mathbf 1}
\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Consider integral matrices on pairs of words, invariant under simultaneous
permutations of positions. At each prime \(p\) we compare the best
congruence precision attainable by an invariant matrix over the
\(p\)-adic integers of rank at most \(T\) with the precision allowed by
the integral equations of the rational low-rank span.
We give an intersection criterion for bounded loss and determine the
first failure on sums of osculating spaces of Kronecker powers.

Fix the row alphabet size \(d\ge2\). For all sufficiently large lengths
\(N\), uniformly when \((\log T)/N\) stays below \(\log d\) by a fixed
positive amount, let \(K\) be the largest row difference
\(\lambda_1-\lambda_d\) of a partition of \(N\) with at most \(d\)
parts and Specht dimension greater than \(T\).
The polynomials \(Z\mapsto\ell(Z^{\otimes N})\), as \(\ell\) ranges over
the rational annihilator of the low-rank span, separate jets of total length
at most \(K+1\) at any projectively distinct rational centres of full row rank.
At each fixed full-row-rank centre the ratio of the equation modulus to
the attainable modulus is bounded exactly through order \(K\).
For \(d\ge3\) and a limiting rate strictly between zero and \(\log d\),
failure at total length \(K+2\) at two or more centres occurs precisely
on rank-one square-zero shear lines. We compute the rank of the unique
obstruction up to scale. For two rows we determine the exact order at
one centre for every length with a nonempty set of high indices.
We give integral bounds and a logarithmic correction to the cutoff.
For fixed \(N,T\) with \(K\) defined, let
\(0\le\beta_1\le\cdots\le\beta_d\) be integers.
For pure powers of integral
rectangular centres with Smith factors \(c m^{\beta_i}\), two valuation
formulas give the ratio \(m^e\) with one integer \(e\ge0\) for all
positive integers \(c,m\) and all such centres.
Our Lean proofs construct the binary blocks directly and derive the
Schur--Weyl decomposition, highest weights and Specht dimensions
used in general dimension.
\end{abstract}

\section{Two moduli and the order of contact}\label{sec:problem}
Fix positive integers \(N,T\) and \(2\le d\le b\).
Rows and columns are words of length \(N\) on \(d\) and \(b\) letters.
Write \(\Inv(R)\) for the matrices over \(R\) invariant under simultaneous
permutation of the positions in the two words. All ranks are matrix ranks. We write \(\ZZ_p\) for the \(p\)-adic integers.
Put
\[
 L_T=\Span_{\QQ}\{B\in\Inv(\QQ):\rk B\le T\}.
\]
An integer matrix in this space can be a sum of many terms of rank at
most \(T\). We ask how much is lost by imposing just the linear
equations shared by those terms.

For \(Y\in\Inv(\ZZ)\setminus L_T\) define
\begin{align}
 s_p(Y)&=\max\{j\ge0:\ \exists B\in\Inv(\ZZ_p),\
        \rk_{\QQ_p}B\le T,\ B\equiv Y\pmod{p^j}\},\notag\\
 F_T(Y)&=\prod_p p^{s_p(Y)},\qquad
 G_T(Y)=\gcd_{\ell}|\ell(Y)|,\qquad Q_T(Y)=G_T(Y)/F_T(Y).
 \label{eq:moduli}
\end{align}
The forms \(\ell\) are all integer linear forms on the invariant lattice
whose rational extensions vanish on \(L_T\). The approximant may vary
with the prime. Write \(\mathcal B_T(W)\) for boundedness of \(Q_T\)
on the integer points of \(W\setminus L_T\) having full row rank.

For a matrix \(X\in\Mat_{d,b}(\QQ)\) of rank \(d\), use the directional
coefficient definition of the osculating space
\begin{equation}\label{eq:jet}
 J_k(X)=\Span_{\QQ}\{[z^j](X+zD)^{\otimes N}:
      D\in\Mat_{d,b}(\QQ),\ 0\le j\le k\}.
\end{equation}
Equivalently, place \(j\) labelled directions in distinct positions,
fill the others with \(X\), and sum over all placements. Indeed, for
\(D_1,\ldots,D_j\) the sum equals
\[
 \sum_{S\subseteq\{1,\ldots,j\}}(-1)^{|S|}
 [z^j]\Bigl(X+z\sum_{i\notin S}D_i\Bigr)^{\otimes N}.
\]
Inclusion and exclusion retains just the terms using every direction
once. Setting all directions equal gives \(j!\) times the directional
coefficient. Summing over permutations of all \(N\) labelled factors
adds a factor \((N-j)!\) for \(j\le N\). For \(j>N\) both the placement
sum and the coefficient vanish.

At a single point the centre stays fixed when we vary the directions and form rational
linear combinations. The finite-dimensional question is whether the bound
in \(\mathcal B_T(J_k(X))\) can be chosen independently of the coefficients
in these combinations. We allow it to depend on \(X,N,T,k\).

\paragraph{Context.}
For one modulus and unrestricted lifts, the Smith diagonal determines
the minimum rank \cite[Lemma~8]{Nilsson}. In the invariant binary
setting, Odagiri \cite[Definition~1.1 and Theorems~1.2, 3.2]{Signs}
studies sign matrices modulo four and characterizes which moduli
allow the removal of a final interval of harmonic blocks of an
integer matrix. Here the approximants must be invariant, and we
compare a rank constraint with its rational span as the modulus varies.

The geometric counterpart of \eqref{eq:jet} is the osculating space
at a Veronese point \cite[Remark~2.2, (*)]{BCGIearly}. Bernardi et al.\
\cite[Section~1.1 and Lemma~1.2]{BCGI} relate higher secants of the
osculating variety to interpolation at general points. Our centres may be arbitrary full-rank points. The test polynomials must use only specified components
of the invariant dual. This restriction calls for one common row
flag across several minors.

\paragraph{The cutoff.}
Pad partitions of \(N\) with zeroes to length \(d\). For a partition
\(\lambda\), write \(l_i=\lambda_i+d-i\). For the Specht dimensions and the selected shapes put
\begin{equation}\label{eq:hook}
 f^\lambda=N!\,\frac{\prod_{i<j}(l_i-l_j)}{\prod_i l_i!},\qquad
 \HT=\{\lambda:f^\lambda>T\},\qquad
 K=\max_{\lambda\in\HT}(\lambda_1-\lambda_d).
\end{equation}
We use \(K\) only when \(\HT\) is nonempty. In two rows this gives
\(f_i=\binom Ni-\binom N{i-1}\) for the Specht dimension at \((N-i,i)\).
Binomial coefficients are zero when the lower index is out of range.
All logarithms are natural.

Write \(s_i\ge1\) for the length requested at the point \([X_i]\).
The centres \(X_i\) are rational of full row rank and the projective
points are distinct. Set
\[
 S=\sum_{i=1}^r s_i,\qquad W=\sum_{i=1}^r J_{s_i-1}(X_i),\qquad
 \mathcal P_T=\{Z\mapsto \ell(Z^{\otimes N}):\ell\in L_T^\perp\}.
\]
Here the annihilator is taken over \(\QQ\). To separate these jets
means to realize arbitrary Taylor polynomials of degrees less than
\(s_i\) in affine projective charts at all the points simultaneously.
Each such polynomial has \(\binom{db+s_i-2}{db-1}\) coefficients.

\begin{theorem}[Uniform separation and the first failure]\label{thm:rate}
Fix \(d\ge2\) and \(\varepsilon>0\). For all sufficiently large \(N\)
depending only on these two parameters, all integers
\(1\le T\le\exp(N(\log d-\varepsilon))\) and every \(b\ge d\),
the set \(\HT\) is nonempty and the following hold.
\begin{enumerate}
\item If \(S\le K+1\), then \(\mathcal P_T\) separates the jets,
\(W\cap L_T=0\) and \(\mathcal B_T(W)\) holds.
\item For any full-row-rank centre \(X\),
\(\mathcal B_T(J_k(X))\) holds exactly when \(k\le K\).
The space \(J_{K+1}(X)\cap L_T\) contains a matrix of rank greater than \(T\).
\end{enumerate}
Now let \(d\ge3\) and \((\log T)/N\to t\in(0,\log d)\).
For all sufficiently large \(N\) along this sequence, if \(r\ge2\) and
\(S=K+2\), the following three conditions are equivalent.
\begin{enumerate}
\item[\rm(i)] \(\mathcal B_T(W)\) fails.
\item[\rm(ii)] \(W\cap L_T\ne0\).
\item[\rm(iii)] There exist \(X_0\in\Mat_{d,b}(\QQ)\) of rank \(d\),
\(R\in\Mat_{d,d}(\QQ)\) with \(\rk R=1\) and \(R^2=0\),
and pairwise distinct \(z_1,\ldots,z_r\in\QQ\) such that
\[
 [X_i]=[(I_d+z_iR)X_0]\quad(1\le i\le r).
\]
\end{enumerate}
When these conditions hold, \(W\cap L_T\) is one-dimensional. Its nonzero
elements have the rank given in \eqref{eq:shearrank}, which exceeds \(T\).
\end{theorem}

Section~\ref{sec:inputs} constructs the general coefficient spaces
from characteristic-zero representation theory. Section~\ref{sec:two}
gives a direct construction for two rows. Section~\ref{sec:scope}
describes the proof of the representation formulas in Lean.

For pure powers all lengths are one. Thus \(K+2\) is the least
number of distinct projective centres giving unbounded loss in the
last regime. Collinearity alone does not suffice.

\begin{example}\label{ex:first}
Take \(d=b=3,N=10,T=75\). Here \(K=6\). Seven distinct full-rank
points impose independent conditions on \(\mathcal P_T\).
At eight distinct points \(X_i\) on \(I_3+zE_{13}\) the evaluations
on \(\mathcal P_T\) have a unique relation up to scale. Its coefficients
\(c_i\) give a matrix \(\sum_i c_i\pow{X_i}\) of rank \(342\).
The eight powers themselves are independent. At eight distinct full-rank
points on \(\operatorname{diag}(1+z,1,1)\) even the evaluations on
\(\mathcal P_T\) are independent. Section~\ref{sec:example} checks the finite hypotheses
that allow these conclusions without an asymptotic bound on \(N\).
\end{example}

\paragraph{Why the threshold is a width.}
View each proper column of a Young diagram as the size of a minor.
For interpolation each such column can supply a linear term or
kill the value at a different point. Along a shear, every such
minor has degree at most one, while a full determinant is constant.
The number of proper columns is exactly the width in \eqref{eq:hook}.
Forcing a rank above \(T\) at one point requires a different argument
from counting conditions. We combine a two-letter mixed coefficient
with a partition-dependent count of active positions.

\paragraph{Relation to interpolation.}
We use the length convention of jet ampleness
\cite[equation~(1)]{GZ} for a selected subsystem on the full-rank
locus. For square matrices of size \(d\ge3\) the rank-one directions, modulo the
identity, also occur in the description of minimal rational curves
on the wonderful compactification of the adjoint group of type A
\cite[Theorem~1.1(iii) and Proposition~5.1]{BF}.
In that description rank-one directions can be semisimple or
nilpotent. In the positive-rate regime of Theorem~\ref{thm:rate}
for \(d\ge3\), a second high partition separates the two cases.
For two rows both can give relations, as Theorem~\ref{thm:binaryline}
shows.

Even at order zero, the bound can depend strongly on the centre.
For \(d=3,N=10,T=75\), every integral matrix with Smith factors
\(c,cm,cm\) gives \(Q_T(\pow X)=m\) for arbitrary positive integers
\(c,m\). Section~\ref{sec:arithmetic} obtains this from two order
statistics. Section~\ref{sec:cost} determines how the exponent
of \(m\) varies with the length at a fixed positive rate.

We first reduce the arithmetic question to an intersection criterion
using ordinary matrix rank. This reduction needs no representation
theory, even for descent from the local fields.

\section{A criterion on a fixed space}\label{sec:criterion}

\begin{lemma}[Compression to a rational line]\label{lem:corner}
Let \(k\) be any field of characteristic zero. For every nonzero
invariant square matrix \(H\) over \(k\) on words there are invariant
rational matrices \(X,Y,P\) and \(t\in k^\times\) such that
\(XHY=tP\ne0\).
\end{lemma}
\begin{proof}
Number the letters and put \(m(x)=\sum_i x_i\). Write
\(E_{uv}\) for the zero-one matrix of the orbit of the pair \((u,v)\).
Choose an invariant rational \(U\) and words \(x,y\) with
\((UH)_{xy}\ne0\) minimizing \(m(x)\). Set
\[
 X=E_{xx}U,\qquad Y=E_{yx},\qquad Q=XHY .
\]
The entry \(Q_{xx}=t\) is a positive integer multiple of
\((UH)_{xy}\), since every contributing summand has the same value.
Both indices of each nonzero entry of \(Q\) are permutations of \(x\).
All diagonal entries on this orbit equal \(t\). For every invariant
rational \(V\), row \(z\) of \(VQ\) vanishes if \(m(z)<m(x)\), by
minimality applied to \(VX\).

For distinct permutations \(u,v\) of \(x\), take the coordinatewise
minimum \(z=\min(u,v)\). Then \(m(z)<m(x)\), so
\[
 0=(E_{zu}Q)_{zv}=\sum_{s:\,(z,s)\sim(z,u)} Q_{sv},
\]
where \(\sim\) denotes simultaneous permutation. Each such \(s\)
satisfies \(s\ge z\). If \(\min(s,v)=z\), the pair \((s,v)\)
belongs to the orbit of \((u,v)\). Indeed, for any function \(g\) of
two letters, summing
\[
 g(s_i,v_i)+g(z_i,z_i)=g(s_i,z_i)+g(z_i,v_i)
\]
gives the same total as for \(u\) in place of \(s\).
Indicators of letter pairs give equality of their multiplicities, so
matching the positions of each pair gives the required permutation.
Thus at least one summand, the one for \(s=u\), and all others with
this minimum equal \(Q_{uv}\). For every remaining term,
\(m(\min(s,v))>m(z)\). Descending induction on this sum shows that
each entry belongs to \(\QQ t\). Dividing by \(t\) gives \(P\).
\end{proof}

\begin{lemma}[Descent of the equations]\label{lem:descent}
Every integral linear form on the ambient matrix space that vanishes
on \(L_T\) vanishes on all invariant matrices of rank at most \(T\)
over any field \(k\) of characteristic zero.
\end{lemma}
\begin{proof}
Sum the form over all simultaneous permutations. On invariant inputs
this multiplies its value by \(N!\), so we may work with the resulting
form \(B\mapsto\operatorname{tr}(CB)\) for an invariant rational
matrix \(C\) of the reverse size. For every invariant rational square
matrix \(D\) on row words of rank at most \(T\) we have \(CD=0\).
Indeed, \(D(CD)^\top\) is invariant of rank at most \(T\), and
\(\operatorname{tr}(CD(CD)^\top)=0\) is a sum of rational squares.

Let \(B\) be invariant over \(k\) of rank at most \(T\). If \(BC\ne0\),
Lemma~\ref{lem:corner} gives \(XBCY=tP\ne0\). A nonzero rational minor
stays nonzero over \(k\), so \(\rk P\le T\). Apply the previous paragraph
to \(D=YP^\top X\). Cyclicity of trace gives
\[
 t\operatorname{tr}(PP^\top)
  =\operatorname{tr}(XBCYP^\top)
  =\operatorname{tr}(BC D)=0 ,
\]
a contradiction. Hence \(BC=0\) and the form vanishes.
\end{proof}

\begin{definition}[Rational block data]\label{def:blocks}
Take finitely many invariant rational matrices \(E_a\) spanning the
invariant space. For each \(a\) specify a nonnegative integer \(w_a\)
and a factorization of \(E_a\) through \(\QQ^{w_a}\). Require rational
matrices \(P_a,R_a\) of the appropriate sizes with
\[
 P_a E_b R_a=\ind_{a=b} I_{w_a}.
\]
We call indices with \(w_a>T\) high. In the intended Schur--Weyl
coordinates an index records a partition and two multiplicity indices.
The factorization and extraction maps are inclusions and projections
for copies of the same simple module. No integral splitting is required.
\end{definition}

\begin{lemma}\label{lem:local}
The two moduli in \eqref{eq:moduli} are positive and finite, and
\(F_T\mid G_T\). Under Definition~\ref{def:blocks}, for
\(Y\in\Inv(\QQ)\),
\begin{equation}\label{eq:high}
 Y\in L_T\quad\Longleftrightarrow\quad P_aYR_a=0\quad(w_a>T).
\end{equation}
\end{lemma}
\begin{proof}
Outside \(L_T\) the rank exceeds \(T\). Fix a nonzero minor of order
greater than \(T\). Each admissible prime power divides this integer
minor, so the local exponents have maxima, almost all zero. The
product \(\prod_p p^{s_p(Y)}\) is the largest positive integer admitting the prescribed local
approximations separately at all its prime powers.

Every integral form on the invariant lattice extends to an integral form on
the ambient lattice. Indeed, choose one representative of each orbit of
entries and repeat its value on the orbit to obtain a lattice retraction.
A rational linear form separating \(Y\) from \(L_T\), after clearing
denominators, gives a nonzero value. This proves positivity and finiteness
of the gcd. By Lemma~\ref{lem:descent} the equations vanish on each
local approximant, so each \(p^{s_p(Y)}\) divides this gcd.

The rational spanning property persists over any field of characteristic
zero. To see this, write an invariant matrix as the sum of its distinct
entry values times their zero-one indicator matrices. Expand each indicator
over \(\QQ\). If the coefficient of \(E_a\) is nonzero then compression
by \(P_a,R_a\) gives that scalar times \(I_{w_a}\), so the rank is at
least \(w_a\). Thus every low-rank matrix uses only indices with
\(w_a\le T\). Conversely each such unit has rank at most \(T\) by its
factorization. This proves \eqref{eq:high}.
\end{proof}

\begin{theorem}[Intersection criterion]\label{thm:fixed}
Let \(W\) be a rational subspace of \(\Inv(\QQ)\) containing a full-row-rank point and
a point outside \(L_T\). Then
\[
 \mathcal B_T(W)\quad\Longleftrightarrow\quad
 \rk B\le T\ \text{ for every }B\in W\cap L_T .
\]
The rank condition alone gives a positive integer \(D\) such that
\(G_T(Y)\mid D F_T(Y)\) for every integer \(Y\in W\setminus L_T\),
even without a full-rank requirement.
\end{theorem}
\begin{proof}
Choose a complement of \(W\cap L_T\) in \(W\). Project onto it along
the sum of \(L_T\) and a complement of \(W+L_T\) in the ambient space.
The resulting projection \(P\) kills \(L_T\) and satisfies
\(Y-PY\in W\cap L_T\) for \(Y\in W\).
Choose \(D>0\) clearing its denominators. Each entry of \(DP\) is
an integral equation. Put \(G=G_T(Y)\), \(g=\gcd(D,G)\),
\(a=D/g\) and \(n=G/g\). Then \(E=DPY/G\) is integral and
\[
 aY-nE=a(Y-PY)\in W\cap L_T .
\]
Choose \(s\) with \(sa\equiv1\bmod n\). The single integer matrix
\(s(aY-nE)\) is an admissible approximant modulo \(n\) at every prime
dividing \(n\). Hence \(n\mid F_T(Y)\), as required.

Conversely, clear denominators in a point \(B\in W\cap L_T\) of rank
greater than \(T\). Choose an integral full-row-rank \(X_0\in W\)
outside \(L_T\). Such a point exists because if the initial full-rank
point lies in \(L_T\), after clearing denominators we can add an integral
outside point times a prime preserving a maximal minor of the initial
point. Fix a prime \(q\) preserving a maximal minor of \(X_0\). For
arbitrarily large primes \(p>q\) preserving a nonzero minor of \(B\)
of order greater than \(T\), take
\[
 Y=qB+pX_0 .
\]
It is outside \(L_T\) and has full row rank modulo \(q\).
Reduction modulo \(p\) gives rank greater than \(T\), so \(p\nmid F_T(Y)\).
All the equations give multiples of \(p\). By Lemma~\ref{lem:local},
\(pF_T(Y)\mid G_T(Y)\), proving unboundedness.
\end{proof}

\section{The selected polynomial system}\label{sec:inputs}
Before studying jets, we identify the polynomials on which they
must be tested. This step uses characteristic-zero representation
theory. We spell out the rational structures because the two word
alphabets can differ and the positions can repeat.

\subsection{Rational coordinates}
Write \(U_c=\QQ^c\) and \(M_c=U_c^{\otimes N}\). Fix a rational
Specht module \([\lambda]\) with basis for each partition of \(N\),
and take
\[
 S_\lambda U_c=\operatorname{Hom}_{S_N}([\lambda],M_c).
\]
We use the following standard facts. The Specht modules are split
simple and exhaust the simple modules. Evaluation gives the
Schur--Weyl decomposition
\[
 M_c=\bigoplus_{\ell(\lambda)\le c} [\lambda]\otimes S_\lambda U_c .
\]
The nonzero \(S_\lambda U_c\) are absolutely irreducible polynomial
representations. The Frobenius dimension formula for \([\lambda]\)
is \eqref{eq:hook}. See \cite[Ch.~III, Theorem~1.6 and the proof of
Corollary~1.7]{Kraemer} for rational forms, and Corollaries~2.4,
2.7 and~5.9 for the decomposition, length and dimensions. Extending
scalars preserves dimension. Schur's lemma descends by extending
an intertwiner and applying a rational linear retraction of
\(\mathbb C\) onto \(\QQ\) to its entries.

In any ordered basis of \(U\) write
\(\chi_w(L)=\prod_j L_{jj}^{w_j}\) for a nonnegative integral tuple \(w\).
The highest-weight theorem says that if a nonzero vector in
\(S=S_\lambda U\) transforms by \(\chi_w\) under all invertible
upper triangular matrices, then \(w=\lambda\). See
\cite[Section~3.1]{PTY} for the labels over \(\QQ\) and
\cite[Theorems~3.3 and~3.8]{Goodman} over \(\mathbb C\).

The same conclusion holds if a nonzero covector satisfies
\(\ell(S_\lambda L\,v)=\chi_w(L)\ell(v)\) for all \(v\) and all
invertible lower triangular \(L\). Indeed, the pairing
\(\operatorname{tr}(FG^\top)\) on the intertwining matrices is positive definite.
Here \(S_\lambda L\) acts by left multiplication by \(\pow L\),
so its adjoint acts by \(\pow{(L^\top)}\). Thus the vector
representing \(\ell\) has the required upper triangular character.

An invariant rectangular matrix is an equivariant map \(M_b\to M_d\).
Postcomposition defines \(S_\lambda Z\) for every linear map
\(Z:U_b\to U_d\). Thus \(\pow Z\) acts by
\(I_{[\lambda]}\otimes S_\lambda Z\), also for singular or
rectangular \(Z\). Choose bases of the multiplicity spaces once.
An elementary matrix between two such spaces, tensored with the
identity of \([\lambda]\), has rank \(f^\lambda\).
Project onto its output copy and include its input copy, using
the same Specht basis. These maps give \(P_a,R_a\) in
Definition~\ref{def:blocks}. Schur's lemma gives the spanning and
extraction identities, and the rank of a tuple of blocks \(U_\lambda\)
is \(\sum_\lambda f^\lambda\rk U_\lambda\). In particular the
projection formula \eqref{eq:high} applies on the whole space.

\paragraph{The integral pairing.}
The positions of a pair of words have a joint histogram, recording
how often each row and column letter occur together. Equal histograms
are equivalent to belonging to the same orbit, by matching positions
within each class. A coordinate on that orbit evaluates on
\(\pow Z\) to the corresponding monomial. Every degree-\(N\)
monomial arises once in this orbit basis, with coefficient one.
Thus the invariant dual is the space of homogeneous polynomials of
degree \(N\), integrally as well as rationally. In particular the
powers span the rational invariant space. Equations on powers can
be checked as polynomial identities since \(\QQ\) is infinite.

\subsection{Products and the two directions of the correspondence}
For any partition \(\nu\) of length at most \(d\), a column of
height \(h\) contributes
\(\det(F_{[h]} Z V)\), with \(V\) an arbitrary \(b\times h\)
matrix and \(F_{[h]}\) the first \(h\) rows of a common row list.
For a full column we take \(\det(ZV)\).
Let \(C_\nu\) be the span of these products over all lists and
independent choices of the \(V\)'s.

\begin{lemma}[Products and support]\label{lem:pieri}
For a diagram \(\nu\), \(C_\nu\) is the matrix coefficient space
of \(S_\nu Z\). Multiplication by a minor of size \(1\le h<d\)
takes this space into the sum of the \(C_\mu\) obtained by adding
one box to each of \(h\) distinct rows. In degree \(N\),
\begin{equation}\label{eq:cauchy}
 \mathcal P_T=\sum_{\lambda\in\HT}C_\lambda .
\end{equation}
\end{lemma}
\begin{proof}
We give a rational proof of the needed part of the Cauchy
decomposition \cite[(1.1)]{RW}. In each degree the orbit pairing
expresses any homogeneous polynomial by a linear functional on
invariant matrices. Its component at a shape \(\lambda\) is determined
by the values on the corresponding matrix units. More precisely, for
each fixed equivariant projection \(P:M_b\to[\lambda]\), these
values are given by the covector
\[
  E\longmapsto \ell(EP),\qquad E\in S_\lambda U_d .
\]
Substitution \(Z\mapsto LZ\) acts here by precomposition with
\(S_\lambda L\). Indeed the functional becomes
\(Y\mapsto\ell(\pow L Y)\) by the orbit pairing. This works
separately for every projection and every degree, with tensor
powers taken in that degree. In particular, vanishing of a given
component is preserved by invertible left and right translations.

With the standard output flag, a product for \(\nu\) transforms by
\(\chi_\nu(L)\) under lower triangular substitutions. At height
\(h\) the first \(h\) rows transform by the leading triangular
determinant, independent of the input vectors. Counting the columns
of height at least \(j\) gives the exponent \(\nu_j\).
The covector criterion forces every other component to vanish.
For an arbitrary list complete its longest independent prefix to
a basis. Every proper minor extending past that prefix vanishes.
The same basis change therefore treats all nonvanishing products
simultaneously. It changes each full factor by a determinant scalar.

For the reverse inclusion, the leading product using the first
\(h\) input vectors at each height takes value one at the projection
onto the first \(d\) letters, as in the usual highest-weight
construction \cite[Section~2.4]{HPPRS}. Its rational translates
span the whole component. Here is a direct argument for this
irreducibility assertion. Invertible rational powers span the square
invariants. Indeed a functional vanishing on these powers gives a
polynomial whose product with the determinant vanishes everywhere.
The polynomial identity principle and the orbit pairing finish the
argument. Thus the translate span of any nonzero coefficient
\(Z\mapsto\ell(\pow Z)\) contains all functions
\[
  Z\longmapsto\ell(Y\pow Z W)
\]
with square invariant \(Y,W\). Choose a unit on which \(\ell\)
is nonzero. Multiplying on either side by matrix units selects any
entry of the same component, multiplied by this nonzero scalar.
The space of products is stable under both changes of variables,
proving equality.

For clarity we prove the exterior Pieri inclusion directly. It
holds at every proper height \(h\). It agrees with the exterior
rule \cite[Ch.~III, Theorem~6.5]{Kraemer}, written as a horizontal
strip in the column convention of \cite[Theorem~1.3]{SW}. Fix a
shape \(\lambda\) in degree \(|\nu|+h\) outside the indicated list.
By translation and multilinearity it suffices to multiply a
standard-flag product for \(\nu\) by a minor on specified output
rows \(i_1,\ldots,i_h\), allowing arbitrary input vectors. Repeated
rows give zero. Induct on \(\sum_r i_r\). Under \(Z\mapsto LZ\)
the minor expands over row choices \(j_r\le i_r\), with coefficient
\(\prod_r L_{i_rj_r}\). All terms with any strict inequality
have zero \(\lambda\)-component by induction. In that component
the product thus transforms by
\(\chi_{\nu+\mathbf 1_{\{i_1,\dots,i_h\}}}\).
The covector criterion forces it to vanish, since the proposed
weight differs from \(\lambda\), including when it fails to be a
partition. For height \(d-1\) the omitted row determines the strip.
Finally \eqref{eq:high} and the orbit pairing give \eqref{eq:cauchy}.
\end{proof}

\paragraph{A trace proof of the high-space identity.}
For rectangles, the Pieri inclusions at heights \(1\) and \(d-1\)
suffice if each \(C_\lambda\) lies in the span of the diagonal entries
of \(P\pow Z E\). Here \(P\) projects equivariantly to a split
simple module of dimension \(f^\lambda\), and \(E\) maps it
equivariantly to the input tensor space. Both maps may vary.
The construction above supplies these data. On invariant matrices
\(Y\), \(PYE\) is scalar. Thus a high entry vanishes on \(L_T\).
To see the other inclusion in \eqref{eq:cauchy} from these weaker
inputs, use the one-box rule repeatedly on each monomial. Subtract
the high terms. Each remaining entry, for \(r=f^\lambda\le T\),
is \(\operatorname{tr}(EPY)/r\). Their sum is
\(\operatorname{tr}(CY)\) with \(C\) in the low span for the reversed
alphabets. Indeed, for a chosen \(\ell\in L_T^\perp\), the remainder
after subtracting the high terms still annihilates \(L_T\). Its
values on powers determine it on all invariant matrices. Thus
\(\operatorname{tr}(CY)=0\) on \(L_T\). Setting \(Y=C^\top\),
which belongs to \(L_T\) by transposition, gives
\(\sum_{ij}C_{ij}^2=0\), hence \(C=0\).

A high shape also ensures \(\pow X\notin L_T\) at every full-rank
centre. Use a right inverse of \(X\), taking its first \(h\) columns
at each height, with the standard output flag. The resulting
product has value one.

\paragraph{Square matrices.}
For square word matrices use the blocks above, labelled by \(\mu(a)\)
with \(w_a=f^{\mu(a)}>0\). The space \(C_a=C_{\mu(a)}\) is stable
and irreducible under \(f(X)\mapsto f(UXV)\) for rational invertible
\(U,V\). It contains both the coefficient
\(X\mapsto(P_a\pow X R_a)_{11}\) and the polynomial
\begin{equation}\label{eq:seed}
 D_\mu(X)=\det(X)^{\mu_d}
  \prod_{j=\mu_d+1}^{\mu_1}\Delta_{\#\{i:\mu_i\ge j\}}(X),
 \qquad \mu=\mu(a),
\end{equation}
where \(\Delta_h\) is the leading principal minor of order \(h\).
On the shear \(I_d+zE_{1d}\) we need a degree bound only for the
coefficients multiplying matrices of rank greater than \(T\).

\begin{lemma}\label{lem:translates}
For any integers \(T,K\ge0\)
such that \(\mu_1(a)-\mu_d(a)\le K\) whenever \(w_a>T\),
the line expansion \eqref{eq:line} holds. In particular this applies
when \(\HT\) is nonempty and \(K\) is given by \eqref{eq:hook}.
\end{lemma}
\begin{proof}
For two letters, set \(v=0\) in \eqref{eq:column}. In the basis
\(1,y,\ldots,y^{N-2i}\) of block \((N-i,i)\), column \(j\) is \((y+z)^j\), so the coefficient
of the unit \(E^i_{\ell j}\) of rank \(f_i\) is
\(\binom j\ell z^{j-\ell}\) for \(\ell\le j\), and zero otherwise.
In a high block \(j\le N-2i\le K\). Pad the product by ones.

For \(d\ge3\), the span of \(X\mapsto D_\mu(PXQ)\) over rational \(P,Q\)
is stable. Its intersection with \(C_a\) contains \(D_\mu\),
which takes value one at \(I_d\). By irreducibility this span contains
the entire coefficient space. In each translate, expand the rows
of every minor using \(P\), and then the columns using \(Q\).
By multilinearity this gives a fixed linear combination of coordinate
minors. A repeated row contributes zero. The full determinant power
is a scalar multiple of \(\det(X)^{\mu_d}\). For a high index the
number of remaining factors is \(\mu_1-\mu_d\le K\).
Thus Lemma~\ref{lem:line} applies.
\end{proof}

\section{The chart and the permitted products}\label{sec:chart}
We first reduce to the centre \(P=[I_d\ 0]\). The extra columns
in this chart will be indexed by the original \(b\) columns.
They allow an integral change of variables in Section~\ref{sec:arithmetic}.
For simultaneous jets the ordinary chart has only \(b-d\) extra columns.

\begin{lemma}[Change of columns]\label{lem:transport}
If \(J_k(P)\cap L_T=0\) for this enlarged chart, the same holds for
every \(d\times b\) centre \(X\) of full row rank. In the opposite
direction a rank \(>T\) point in \(J_k(I_d)\cap L_T\) gives one in
\(J_k(X)\cap L_T\).
\end{lemma}
\begin{proof}
Right multiplication by \(\pow V\) takes \(J_k(X)\) into \(J_k(XV)\),
by applying it to each pencil in \eqref{eq:jet}. It preserves simultaneous
permutation invariance and cannot raise rank. Applying it to the generators
of \(L_T\) gives the corresponding inclusion for \(L_T\).
For a right inverse \(C\) of \(X\), set
\[
 U=[C\ \ I_b-CX],\qquad V=\begin{bmatrix} X\\ I_b\end{bmatrix}.
\]
Then \(XU=P\) and \(UV=I_b\). Any point in the original intersection
maps to zero after multiplication by \(\pow U\). Multiplying back by
\(\pow V\) recovers it. For the second statement multiply on the right
by \(\pow X\), which has right inverse \(\pow C\). This also proves that
\(\pow X\) has full row rank.
\end{proof}

Use the chart \(Z_{11}=1\) at \(P\). Its chart variables are the off-diagonal entries in the first \(d\) columns,
the entries in the extra columns and the \(d-1\) forms
\[
 (e_i+e_1)^\top Z(e_i-e_1)\qquad(2\le i\le d).
\]
In the last display the column vectors use the first \(d\) positions.
These forms recover the missing diagonal entries by
\(Z_{ii}=1+x_i+Z_{i1}-Z_{1i}\), where \(x_i\) is the displayed form.
Write \(Z(\mathbf x)\) for this polynomial matrix.

\begin{lemma}\label{lem:chart}
Every \(Y\in J_k(P)\) can be written entrywise as
\(y(Z(\mathbf x)^{\otimes N})\), where \(y\) is a rational linear
functional on the chart polynomial ring that kills all monomials of
degree greater than \(k\).
\end{lemma}
\begin{proof}
For \(P+zD\) let \(g=1+zD_{11}\), which is invertible in
\(\QQ[[z]]\). The matrix \((P+zD)/g\) has chart variables
\(\mathbf v(z)\) all of constant term zero. For order \(j\le k\)
use \(y(p)=[z^j]g^N p(\mathbf v(z))\). Every monomial of degree
greater than \(k\) contains more than \(j\) factors divisible by \(z\).
The representation follows on generators and passes to sums and scalar
multiples.
\end{proof}

\subsection{Constructing the factors}
For a diagram \(\lambda\) of width \(K\) in \(d\ge3\) rows write
\[
 A=\lambda_1-\lambda_2,\quad B=\lambda_{d-1}-\lambda_d,\quad
 C=\lambda_d,\quad M=\lambda_2-\lambda_{d-1}.
\]
Thus \(K=A+B+M\). Remove all columns of heights \(1,d-1,d\);
the remaining \(M\) columns form the middle block. We will use
the leading \(d\times d\) determinant to power \(C\), together with
one factor for each other column, of size its height. The \(A+B\)
factors of sizes \(1,d-1\) are free, in the sense that their row
choices are independent. In the middle block the ordered rows must
be prefixes of one common list. For \(d=2\) take determinant power
\(m\), \(K\) free linear factors and no middle block. Write \(F\)
for the number of free factors. Our first numerical condition is
\begin{equation}\label{eq:gap}
 (d^2-1)\max(M-1,0)\le F ,
\end{equation}
where \(M=0\) in this binary construction.

\begin{lemma}[Row flags]\label{lem:flags}
Partition the variables into \(d^2-1\) groups as follows. Give each
off-diagonal variable and each contrast its own group. Set \(j(1)=2\)
and \(j(i)=1\) for \(i>1\). Put all new
entries in row \(i\) in the group of \(Z_{i,j(i)}\).
For any one group, every size \(1\le h<d\) admits factors using the
same row flag with initial term \(1\) or any one variable of the group,
with coefficient one.
\end{lemma}
\begin{proof}
For \(Z_{ij}\), take first row \(e_i^\top\) and first column \(e_j\).
For an extra entry in its group, change just the first column to
the requested extra column. For contrast \(i\), use \(e_i^\top+e_1^\top\)
and \(e_i-e_1\). In either case exclude the two original indices
(\(i,j\) or \(i,1\)). Order the remaining \(d-2\) indices once for
this group. Append the first \(h-1\) of them as standard rows
and the same standard columns. At \(P\) the selected matrix is
\(\operatorname{diag}(0,I_{h-1})\). For a constant initial term,
use \(e_i\) as the first column instead. The constant matrix is then
\(I_h\). The group count is \(d(d-1)+(d-1)\).

In the variable case, expand the determinant along the first row.
The upper left entry is the designated variable and its cofactor has
constant term one. Every other summand has two factors with zero
constant term, the entry and its cofactor, since the cofactor
retains the first column below the corner. This proves the assertion
also for size one, with the empty determinant equal to one.
\end{proof}

\begin{lemma}[Triangular tests]\label{lem:triangular}
Under \eqref{eq:gap} every chart monomial of degree at most \(K\)
occurs as the entire lowest homogeneous part of some test. If all
tests vanish on a chart functional of order at most \(K\), that
functional is zero.
\end{lemma}
\begin{proof}
For a monomial of degree \(q\le F\), fill \(q\) free factors with
the requested variables. For \(F<q\le F+M\), some group occurs at
least \(M\) times by \eqref{eq:gap}. Fill the middle block with
those \(M\) occurrences and the remaining \(q-M\) positions with
free factors. In both cases use constant initial terms in all unused
factors. The determinant power has constant term one. Products of
the indicated initial terms give the required monomial. Start with
degree \(K\) and descend. When the functional kills every higher
degree, its value on the constructed test is its value on the requested
monomial. Thus every monomial has value zero, proving the assertion
by linearity.
\end{proof}

\subsection{Several prescribed jets}
We use a finite criterion which need not start with a diagram.
Choose \(C\ge0\) full columns and \(K=F+M\) proper columns of heights
between \(1\) and \(d-1\), of total size \(N\) including full columns.
Of the proper columns \(F\) may use independent row lists. The
remaining \(M\) must use a common row list. Choose the input
vectors independently for each proper minor. For the full columns
choose a single \(V\in\Mat_{b,d}(\QQ)\) and use \(\det(ZV)^C\).

\begin{definition}[Support]\label{def:tests}
A test is any such product. Call the list supported if each test
\(p\) belongs to \(\mathcal P_T\). Equivalently, in the coordinates
of Section~\ref{sec:inputs}, for some linear forms \(c_a\) it satisfies
\begin{equation}\label{eq:expansion}
 p(Z)=\sum_{a:w_a>T}c_a(P_a\pow Z R_a)
\end{equation}
as a polynomial identity. In particular the same coefficients work
at all points and on all local functionals.
\end{definition}

The local construction above works for any of these lists.
For an arbitrary centre choose an invertible column change taking
it to \(P\), by extending its rows to a basis. Thus one may work
with exactly \(b-d\) extra columns. Tests transform into tests.
We next arrange vanishing at the other points.

\begin{lemma}[A common flag for separation]\label{lem:avoid}
At \(P\), fix finitely many matrices \(Y\) not proportional to \(P\).
There is a single row list such that for each of these \(Y\) and
each \(h<d\) a minor of height \(h\) using that list takes value one
at \(P\) and zero at \(Y\).
\end{lemma}
\begin{proof}
Use a row \(r\) and a column \(z\) as variables and put
\(v=r_1z-(rPz)e_1\), so \(rPv=0\).
For each \(Y\), \(rYv\) is a nonzero polynomial. Otherwise,
substitution of \(r=e_1^\top\) gives equality of the first row
of \(Y\) with \(Y_{11}\) times that of \(P\). Substitution of
\(r=e_1^\top\pm e_i^\top\), followed by comparison of the two
signs, gives \(Y_{i1}=0\) and the same proportionality for row \(i\).
Choose rational values making all these polynomials and \(r_1v_2\)
nonzero simultaneously. Extend \(r\) to a basis \(F_0\) of the
annihilator of \(Pv\). Fix a right inverse \(U\) of \(F_0P\).
For each \(Y\), replace every column \(w\) of \(U\) by
\(w-v(rYw)/(rYv)\). At \(P\) the selected matrix is still the
identity. At \(Y\) its first row vanishes. Take leading minors.
\end{proof}

\begin{theorem}[Finite simultaneous separation]\label{thm:cutoff}
Assume \eqref{eq:gap} and \(S\le K+1\). The tests span all prescribed
projective jets of lengths \(s_i\). If the list is supported then
\(W\cap L_T=0\) and \(\mathcal B_T(W)\) holds.
\end{theorem}
\begin{proof}
At a chosen point ask for a monomial of degree \(q<s_i\). Put
\(m=S-s_i\), so \(m+q\le K\).
We will spend \(m\) factors on the other points, one for each unit
of length, by Lemma~\ref{lem:avoid}.
If \(q\le F\), place the \(q\) variables in free factors, and choose
all needed shared factors with the flag of that lemma. Any unused
positions can have constant term one with that same flag, using
the right inverse at the chosen point. If \(q>F\), the pigeonhole
argument of Lemma~\ref{lem:triangular} fills the shared positions
with variables of one group. At least \(m\) free positions remain
for the other points. In both cases the maximal minor can have
value one at the chosen point. Each constructed product has the
specified initial monomial there, and vanishes to the requested
orders elsewhere. Descending through the monomial degrees now
gives arbitrary local data at all points. This interpolation step
uses only the list and the gap. We will also apply it to shorter
lists in Section~\ref{sec:critical}.

Write a member of \(W\) as a sum of the local functionals of
Lemma~\ref{lem:chart} applied to the matrix of powers.
If this sum lies in \(L_T\), the tuple annihilates the restrictions
of all tests. Surjectivity forces every functional to vanish.
The rank implication of Theorem~\ref{thm:fixed} gives boundedness.
\end{proof}

\begin{lemma}[Duality]\label{lem:duality}
If \(S\le N+1\), then the full degree-\(N\) system separates the
jets, \(\dim W=\sum_i\binom{db+s_i-2}{db-1}\), and the codimension
of the image of \(\mathcal P_T\) in the prescribed local data is
\(\dim(W\cap L_T)\).
\end{lemma}
\begin{proof}
Apply the interpolation construction with \(N\) free linear factors.
The transpose of restriction is injective. At a single point its
image is precisely the jet in \eqref{eq:jet}. One inclusion was
proved in Lemma~\ref{lem:chart}. In the reverse direction the degree
\(j\) coefficients in the affine chart are spanned by evaluations
along rational directions, since a homogeneous polynomial vanishing
on all these directions is zero. Summing over the points gives the
image \(W\), with the stated dimension by counting monomials.
The kernel after restriction of the transpose to tests in
\(\mathcal P_T\) corresponds to \(W\cap(L_T^\perp)^\perp\).
\end{proof}

\subsection{Reading support from a diagram}
For \(d\ge3\) use the indicated \(A,B,C,M\) of a partition
\(\lambda\) of width \(K\). By Lemma~\ref{lem:pieri}, the supported
indices of the expansion into coefficient spaces can occur only for
\begin{equation}\label{eq:pieri}
 \mu-\lambda=a'-A e_1+B e_d-b',\qquad
 a',b'\in\ZZ_{\ge0}^{d},\qquad \sum_i a'_i=A,\quad\sum_i b'_i=B .
\end{equation}
Indeed the shared and full factors belong to the type of the
remaining diagram. A free column of height one adds a box anywhere.
One of height \(d-1\) adds a box in all rows except one. The list
is supported if all resulting partitions are high. The same argument
works when only the \(A\) one-box columns are free, setting \(B=0\)
in \eqref{eq:pieri} and retaining all other proper columns in the
shared list. In two rows, start with \(m\) full columns and use
\(K=N-2m\) free factors of height one. The possible shapes are
\((N-i,i)\) with \(m\le i\le\lfloor N/2\rfloor\).

\section{A finite comparison for the hook formula}\label{sec:hook}
We now verify that all the test coefficients in
\eqref{eq:expansion} are attached to high indices under a spacing
condition. Write \(m_i=\mu_i+d-i\), \(H=N+d\), \(P_d=\binom d2\).
Suppose there are real \(D>1\) and \(R\) such that
\begin{equation}\label{eq:spacing}
 \begin{gathered}
 l_i-l_j\ge D\quad(i<j),\qquad
 4H P_d\,\frac{\log D}{D-1}\le R,\\
 l_1-R\ge l_i\ge l_d+R\quad(1<i<d).
 \end{gathered}
\end{equation}
For \(d\ge3\) the last line ensures that moving both endpoints
inwards by \(R\) leaves the first entry maximal and the last minimal.

\begin{lemma}[Endpoint control]\label{lem:move}
Under \eqref{eq:pieri} put \(x=l_1-m_1\), \(y=m_d-l_d\), \(S=x+y\).
Then \(x,y\ge0\), \(\sum_i|m_i-l_i|\le 2S\), and \(S=0\) forces
\(m=l\). For any weights \(v_i\) with \(v_1\ge v_i\ge v_d\),
\begin{equation}\label{eq:weight}
 \sum_i v_i(l_i-m_i)\ge0 .
\end{equation}
\end{lemma}
\begin{proof}
We have \(x=A-a'_1+b'_1\) and \(y=B-b'_d+a'_d\).
The two differences \(a'-A e_1\) and \(B e_d-b'\) have absolute
sums \(2(A-a'_1)\) and \(2(B-b'_d)\). Add these bounds. The weighted
sum is \(\sum_i a'_i(v_1-v_i)+\sum_i b'_i(v_i-v_d)\).
Figure~\ref{fig:move} illustrates the two contributions.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.44cm,y=.44cm]
\foreach \u/\labelname in {0/{\lambda},11/{\mu}} {
 \begin{scope}[shift={(\u,0)}]
 \node at (3.5,1) {$\labelname$};
 \end{scope}}
\foreach \r/\len in {1/7,2/4,3/2,4/1}
 \foreach \i in {1,...,\len} \draw[thin] (\i-1,-\r) rectangle ++(1,1);
\foreach \r/\len in {1/6,2/3,3/3,4/2}
 \foreach \i in {1,...,\len} \draw[thin] (10+\i,-\r) rectangle ++(1,1);
\foreach \u/\v/\s in {6/-1/{a},3/-2/{b},13/-3/{a},12/-4/{b}}{
 \draw[thick,fill=black!14] (\u,\v) rectangle ++(1,1);
 \node at (\u+.5,\v+.5) {\small$\s$};}
\draw[->,thick] (8,-2)--(10,-2);
\end{tikzpicture}
\caption{An illustrative move under \eqref{eq:pieri}. The box marked
\(a\) leaves the first row. The box marked \(b\) enters the last.
The two labels identify the same boxes before and after the move.}
\label{fig:move}
\end{figure}

\begin{proposition}\label{prop:hook}
For \(d\ge3\), under \eqref{eq:pieri} and \eqref{eq:spacing}, \(f^\mu\ge f^\lambda\).
\end{proposition}
\begin{proof}
The log factorials provide the gain. Set
\(C_H(n)=2H\log(n!)-n^2\). Its forward difference
\[
 v(n)=2H\log(n+1)-(2n+1)
\]
is nondecreasing up to \(H-1\). Indeed,
\(\log((n+2)/(n+1))\ge1/(n+2)\) follows from
\(\log z\le z-1\) at \(z=(n+1)/(n+2)\).
Summing the differences in either direction gives
\(C_H(l_i)-C_H(m_i)\ge v(m_i)(l_i-m_i)\).
Apply \eqref{eq:weight} first with \(v(m_i)\), then with \(m_i\),
and finally with the entries of \(l-R e_1+R e_d\).
For \(\delta=l-m\) the last two applications give the nonnegative
terms in
\[
 \langle l+m,\delta\rangle
 =\langle l-R e_1+R e_d,\delta\rangle+\langle m,\delta\rangle+RS,
\]
since \(\delta_1-\delta_d=S\). Consequently
\begin{equation}\label{eq:gain}
 2H\sum_i \log(l_i!/m_i!)\ge
 \sum_i(l_i^2-m_i^2)\ge RS .
\end{equation}

For each pair set \(a=l_i-l_j\), \(b'=m_i-m_j\), so \(a\ge D\),
\(b'\ge1\) and \(a-b'\le2S\). If \(a>b'\), concavity bounds the
slope of \(\log\) on \([b',a]\) by its slope on \([1,D]\).
If \(a\le b'\) there is no loss. Hence
\[
 \log a-\log b'\le 2S\,\frac{\log D}{D-1}.
\]
The sum of these losses is at most \(RS/(2H)\) by
\eqref{eq:spacing}. Comparing with \eqref{eq:gain} proves the claim.
\end{proof}

\begin{corollary}\label{cor:positive}
If \(d\ge3\) and \(\lambda\in\HT\) satisfies \eqref{eq:gap}
and \eqref{eq:spacing}, its list separates jets of total length
at most \(K+1\) for \(K=\lambda_1-\lambda_d\).
\end{corollary}
\begin{proof}
Every final shape in \eqref{eq:pieri} is high by Proposition~\ref{prop:hook}.
Use Theorem~\ref{thm:cutoff}.
\end{proof}

\section{A mixed coefficient for two letters}\label{sec:two}

Fix \(1\le m\le\lfloor N/2\rfloor\). Set \(K=N-2m\), \(r=K+2\), \(u=r-1\). Use two indeterminates and set
\[
 A(v)=\binom{1}{v}(-v,1),\qquad
 H(v,z)=I_2+zA(v),\qquad
 B=[v^uz^u]H(v,z)^{\otimes N}.
\]
The auxiliary variable \(v\) lets us combine directions while keeping
the order in \(z\) fixed at \(u\). In the first block below \(m\)
this will give a diagonal matrix with at most one zero. Direct
expansion gives \(\det H(v,z)=1\).

\paragraph{Binary blocks from substitution.}
We construct the coordinates directly, including at the shorter
lengths used below. Put \(s=N-2i\) for \(0\le i\le\lfloor N/2\rfloor\).
For any rational \(2\times2\) matrix \(M\) let \(B_i(M)\) have
columns indexed by \(0\le j\le s\), written in the basis
\(1,y,\ldots,y^s\), given by
\[
 \det(M)^i(M_{11}+M_{21}y)^{s-j}(M_{12}+M_{22}y)^j.
\]
Substitution gives \(B_i(ML)=B_i(M)B_i(L)\), also at singular
matrices. For \(H(v,z)\) this column is
\begin{equation}\label{eq:column}
 (1-zv(1+vy))^{s-j}(y+z(1+vy))^j .
\end{equation}
The identity holds as a polynomial in \(v,z\), by evaluation at
rational pairs.

Each entry of \(B_i(M)\) is homogeneous of degree \(N\) in \(M\).
Thus the orbit pairing gives a linear map from the square invariant
algebra to the product of all these matrix algebras, sending
\(\pow M\) to \((B_i(M))_i\). Powers span, so this map is multiplicative.
It is surjective. Indeed, interpolating in \(t\) at
\(D_t=\operatorname{diag}(1,t)\) places in the image the projector
\(P_k\) onto the coordinates with \(i+j=k\). Induct on \(i\).
Removing from \(P_i\) the parts in earlier blocks leaves just
the unit at \((0,0)\) of block \(i\). Multiply on the left and right
by the tuples for
\[
 L=\begin{pmatrix}1&0\\1&1\end{pmatrix},
 \qquad R=\begin{pmatrix}1&1\\0&1\end{pmatrix},
\]
then on the outside by \(P_{i+a},P_{i+b}\), respectively.
The result is the unit at \((a,b)\) times
\(\binom sa\), since the first column for \(L\) is \((1+y)^s\)
and the first row for \(R\) consists of ones.

For injectivity, encode a joint histogram \((c_{ij})_{i,j=0,1}\)
by
\[
 i=\min(c_{00},c_{11}),\qquad a=c_{10}+c_{11}-i,\qquad
 b=c_{01}+c_{11}-i .
\]
Here \(0\le a,b\le N-2i\). The margins, total and minimum of the
diagonal determine all four cells, so the invariant dimension is
at most the number of block entries. We call the inverse map
assembly and write \(E^i_{ab}\) for its matrix units.

The trace after assembly vanishes on off-diagonal units and has
one value \(r_i\) on the diagonal units of each block, by cyclicity.
The assembled \(P_k\) has trace \(\binom Nk\) by counting words,
so \(\sum_{i\le k}r_i=\binom Nk\) for \(2k\le N\).
Subtraction gives \(r_i=f_i\). For a tuple \(U\), choose
\(V\) blockwise with \(UVU=U\). Then \(UV\) is idempotent
of the same rank as \(U\) in each block, and the same is true after
assembly. Taking traces gives the rank formula
\(\sum_i f_i\rk U_i\), in particular rank \(f_i\) for each unit.

This calculation also identifies the usual two-row Young
coordinates \cite[Ch.~III, Lemma~2.6]{Kraemer}. In the row-symmetric
quotients use the two rows of a matrix \(Z\) as commuting variables.
Alternating a double column with letters \(a,b\) gives
\(Z_{1a}Z_{2b}-Z_{1b}Z_{2a}\), hence zero or a signed determinant.
The remaining \(s\) entries contribute only the number \(j\) of
second letters. The resulting space is spanned by
\[
 Y_j(Z)=\det(Z)^i Z_{11}^{s-j} Z_{12}^j .
\]
Each occurs by choosing all double columns in order. These are
independent because \(Y_j(Z)=B_i(Z)_{0j}\) and the tuples span.
The identity \(Y_j(ZM)=\sum_a B_i(M)_{aj}Y_a(Z)\) identifies
the action with \(\det^i\otimes\operatorname{Sym}^s\).

\paragraph{An alternative binary support test.}
In the enlarged chart each \(E_a\)
has a label \(i\) with \(0\le2i\le N\), \(w_a=f_i\), and belongs to
the rational span of
\begin{equation}\label{eq:probe}
 (\pow U e_x)c^\top,\qquad
 U\in\Mat_{2,2}(\QQ),\quad x\in\{0,1\}^N,\quad
 \sum_j x_j=i .
\end{equation}
Here \(e_x\) is a word basis vector and \(c^\top\) an arbitrary
covector on the column words.

For the rectangular construction fix a diagonal unit \(E=E^i_{aa}\).
Take a basis \(Y_b\) of the rectangular invariants satisfying
\(EY=Y\). These spaces for the different \(E\)'s sum directly to
all rectangular invariants by the matrix unit rules. Choose
\(Z_c\) in the same space dual to this basis for the trace pairing,
scaled so that \(\operatorname{tr}(Y_b Z_c^\top)=f_i\delta_{bc}\).
This is possible by positivity of the sum of squares.
The corner \(EY_b Z_c^\top E\) is scalar on \(E\), and the trace
identifies it with \(\delta_{bc}E\). Factoring \(E=CD\) with
\(DC=I_{f_i}\) gives the extraction maps \(D,Z_c^\top C\).
They kill the other diagonal summands, while \(Y_b=C(DY_b)\)
gives the rank bound. This constructs the rectangular data in
Definition~\ref{def:blocks}.

Now \(E^i_{0a}Y_b\) has weight \(i\) under \(\pow{D_t}\).
Already \(t=2\) forces its rows to vanish except at words with
exactly \(i\) second letters. Recover \(Y_b\) by left multiplication
by \(E^i_{a0}\). This square invariant is a linear combination
of powers. Expanding each resulting product by rows proves
\eqref{eq:probe}, with no restriction on the input columns.

\begin{lemma}\label{lem:binarytests}
If the indices from \(m\) through the central index are high,
the \(m\)-th power of the front determinant times any \(N-2m\)
linear forms belongs to \(\mathcal P_T\) before restriction to the
chart.
\end{lemma}
\begin{proof}
Write \(p\) for the product. Expanding the linear forms into entries
gives a linear combination of tests. An arbitrary linear form need not
itself be one height-one minor. Realize \(p\) by a functional \(L\)
on word matrices. For each determinant
use two successive positions, fixing the two columns and alternating
the two rows. For each linear factor take the same linear combination of
entry evaluations at one position. Thus \(L(\pow Z)=p(Z)\) and,
after restriction, \(L(y(Z^{\otimes N}))=y(p)\) for every chart
functional \(y\).
On a generator of \eqref{eq:probe} each alternating pair with two
equal letters in \(x\) gives zero, since the two entries come from
the same column of \(U\). If \(i<m\) there must be such a pair.
Thus \(L(E_a)=0\) for \(i<m\). All remaining units are high,
so \eqref{eq:high} gives \(L(L_T)=0\) and \(p\in\mathcal P_T\).
No condition on the dimensions below \(m\) is needed.
Every \(f_i\) is positive by the binomial formula in
Lemma~\ref{lem:interval}. Extracting the
upper-left entry of each compression and multiplying by \(L(E_a)\)
now gives \eqref{eq:expansion}.
\end{proof}

\begin{proposition}\label{prop:two}
If \(f_i\le T\) for \(i<m\) and
\(f_m>T\), then \(B\in J_{K+1}(I_2)\cap L_T\) and
\(\rk B\ge r f_{m-1}>T\).
\end{proposition}
\begin{proof}
Take the \(z^u\) coefficient first. Rational interpolation in \(v\)
at distinct integers, using a degree bound common to the finitely many
entries, expresses the second coefficient as a linear combination of
order-\(u\) directional coefficients. Thus \(B\) lies in the stated
jet. For \(i\ge m\), \eqref{eq:column} has \(z\)-degree at most
\(K\), so only matrix units of rank at most \(T\) remain.

At \(i=m-1\) the degree parameter is \(s=r\). Taking \(z^{r-1}\)
leaves exactly one constant factor in each contributing product.
The resulting column is
\[
 (1+vy)^{r-1}\big((r-j)(-v)^{r-j-1}+jy(-v)^{r-j}\big),
\]
with the first term omitted at \(j=r\). Taking \(v^{r-1}\) now gives
\begin{equation}\label{eq:mixed}
 (-1)^{r-j+1}(r-2j)\binom rj\,y^j .
\end{equation}
Indeed, after the sign is removed, the two contributions are
\((r-j)\binom{r-1}j\) and \(-j\binom{r-1}{j-1}\).
Their sum gives the displayed value, including the endpoints.
The matrix is diagonal with at most one zero, so its rank is at least \(r\).

For the last inequality put \(h=m-1\).
The adjacent binomial identity gives
\[
 (h+1)f_{h+1}=(N-2h-1)\binom Nh,\qquad
 \binom Nh\le(h+1)f_h .
\]
The latter is immediate for \(h=0\), and otherwise follows from
\(\binom N{h-1}/\binom Nh=h/(N-h+1)\le h/(h+1)\).
Hence \(T<f_m\le(r-1)f_{m-1}\le r f_{m-1}\).
\end{proof}

\subsection{A uniform obstruction at one centre}
The binary formula is also useful in higher dimensions. Only two
letters will be active, but the number of ways of placing them matters.

\begin{theorem}\label{thm:mix}
Whenever \(\HT\ne\varnothing\), \(J_{K+1}(X)\cap L_T\) contains
a matrix of rank greater than \(T\) for every full-row-rank centre.
Consequently \(\mathcal B_T(J_k(X))\) fails for every \(k>K\).
\end{theorem}
\begin{proof}
In two rows apply Proposition~\ref{prop:two} at the first high index.
Assume \(d\ge3\). Take \(\lambda\in\HT\) of width \(K\), write
\(a=\lambda_1,\ b_0=\lambda_2,\ c=\lambda_d,\ u=a-c+1\).
We have \(b_0\ge1\) since the one-row shape has dimension one.
Use
\[
 A(v)=(e_1+ve_d)(-ve_1^\top+e_d^\top),\qquad
 B=[v^uz^u](I_d+zA(v))^{\otimes N}.
\]
For every rational \(v\), \(A(v)\) is conjugate to \(E_{1d}\).
Thus every coefficient of a high block has \(z\)-degree at most
\(K\), by Lemma~\ref{lem:translates}. Equivalently one can use the
minor expansion directly, since a rank-one perturbation gives minors
of degree at most one and the determinant is one. Interpolation in
\(v\) now gives \(B\in J_u(I_d)\cap L_T\).

The positions and values of the middle letters give invariant
summands for \(B\). Retain the assignments with \(b_0-1\) letters
of type \(2\) and \(\lambda_i\) of type \(i\) for \(3\le i<d\).
There remain \(n=a+c+1\) active positions. In the binary block at
index \(c\), \(n-2c=u\), so \eqref{eq:column} gives at the top degree
\[
 [v^u](-v)^{u-j}(1+vy)^u=(-1)^{u-j}\binom uj y^j .
\]
This diagonal block is invertible. With \(D=\prod_{i=2}^{d-1}\lambda_i!\)
the rank is therefore at least
\[
 L=\frac{N!\,b_0}{(a+c+1)!\,D}(u+1)f^{(a+1,c)}.
\]
For comparison, rewrite \eqref{eq:hook} as a multinomial times
\(\prod_{i<j}\frac{l_i-l_j}{l_i-(d-j)}\).
For \((i,j)=(1,2)\) the factor is \((a+1-b_0)/(a+1)\),
at most \(u/(a+1)\) since \(b_0\ge c\). Every other factor
is at most one. Hence
\[
 f^\lambda\le U=\frac{N!}{a!c!D}\frac{u}{a+1}
    =\frac{N!}{(a+c)!D}f^{(a,c)},\qquad
 \frac LU=\frac{b_0(u+1)^2}{u(a+2)}>1.
\]
Indeed the numerator minus the denominator of the last ratio is
\((b_0-1)u^2+(2b_0-c-1)u+b_0>0\).
Lemma~\ref{lem:transport} carries the obstruction to every centre.
The high products of Section~\ref{sec:inputs} detect the full-rank
outside point \(\pow X\). Apply Theorem~\ref{thm:fixed} and nesting
of the spaces \(J_k(X)\).
\end{proof}

This argument varies the direction with \(v\). For the classification
of critical configurations we will need a rank bound on a single line.

\section{A disjointness matrix for three or more letters}\label{sec:many}
Number the letters \(1,\ldots,d\) in the same order as the chart
rows and the principal minors in Section~\ref{sec:inputs}. Thus
\(E_{1d}\) sends \(e_d\) to \(e_1\). Set \(u=K+1\) and
\[
 P(z)=(I_d+zE_{1d})^{\otimes N},\qquad B_u=[z^u]P(z).
\]
Write \(w_d(N,u)\) for the number of words having \(u\) more
occurrences of letter \(d\) than of letter \(1\).
Here and in Proposition~\ref{prop:shearrank}, which also covers two
letters, we use the expansion
\begin{equation}\label{eq:line}
 P(z)=\sum_\gamma w_\gamma(z)E_\gamma,\qquad z\in\QQ ,
\end{equation}
with a finite family of fixed invariant rational matrices. For every
\(E_\gamma\) of rank greater than \(T\), require
\(w_\gamma(z)=c_\gamma\prod_{i=1}^K(a_{\gamma i}+b_{\gamma i}z)\)
with rational coefficients. For the remaining indices the functions
\(w_\gamma:\QQ\to\QQ\) are arbitrary.

\begin{lemma}\label{lem:line}
A sufficient input for \eqref{eq:line} is rational block data of
positive widths for the square word matrices, where each high
coordinate of \(X^{\otimes N}\), as a function of square \(X\), is a fixed finite
rational linear combination of products of a determinant power and
at most \(K\) coordinate minors.
\end{lemma}
\begin{proof}
For each block use the scalar extracted by its compression.
Positivity of the width makes this scalar unique, so the spanning
property reconstructs the matrix from these coefficients. On
\(I_d+zE_{1d}\) the determinant is one, by a row operation. Each minor
is affine because only one row can vary. Separate the terms of the
linear combination, reusing the same unit in \eqref{eq:line}, and pad
short products by ones. A unit of rank greater than \(T\) necessarily
has high width.
\end{proof}

\begin{lemma}[Compression]\label{lem:compression}
There is a square submatrix of \(P(z)\) of size \(w_d(N,u)\) equal to
\(z^u\) times a nonsingular rational matrix.
\end{lemma}
\begin{proof}
Tag a word by the positions and values of the middle letters
\(2,\ldots,d-1\). For each tag let \(U\) be the remaining positions.
Use tags with \(|U|=2h+u\) for some \(h\ge0\).
Index input words by the \(h\)-set \(S\) of positions in \(U\) bearing
the first letter, filling the rest with the last letter.
Conversely, erasing the active letters and recording the positions
of the first recovers the tag and \(S\) from any word counted by
\(w_d(N,u)\). The difference of the two counts forces \(|U|=2|S|+u\).
For output
words use an \(h\)-set \(R\) of last letters in \(U\) and first letters
elsewhere in \(U\). Swapping the two active letters identifies
the input and output index sets. Different tags give zero entries. For the same
tag the input can reach the output precisely when \(R\cap S=\varnothing\),
in which case \(u\) letters change, with entry \(z^u\).

Complementing \(R\) gives the inclusion matrix of \(h\)-sets in
\((h+u)\)-sets. Its full rank also follows from
Gottlieb \cite[Corollary~2]{Gottlieb}. We give the argument here.
For a fixed tag let \(v\) be in the kernel of the disjointness matrix.
Then \(\sum_{S\cap A=\varnothing}v(S)=0\) for every \(h\)-set \(A\).
Descend on \(|A|\) by adding the equations for
\(A\cup\{i\}\), \(i\in U\setminus A\). Each term disjoint from \(A\)
occurs \(|U|-|A|-h>0\) times when \(|A|<h\).
Thus the sum vanishes for every \(|A|\le h\). Inclusion and exclusion
now gives \(\sum_{S\supseteq R}v(S)=0\) for \(|R|=h\), hence \(v(R)=0\).
\end{proof}

\begin{proposition}\label{prop:many}
Under \eqref{eq:line}, \(B_u\in J_u(I_d)\cap L_T\) and
\(\rk B_u\ge w_d(N,u)\).
\end{proposition}
\begin{proof}
The jet membership follows from \eqref{eq:jet}, and the rank assertion
from Lemma~\ref{lem:compression}. Apply the rational interpolation
functional recovering the coefficient of degree \(u\) on polynomials
of degree at most \(\max(N,K)\), using consecutive integers starting
at zero. Applied to \(P\) it gives \(B_u\). Every term of rank greater
than \(T\) in \eqref{eq:line} has coefficient of degree at most \(K\)
and is killed. The remaining terms belong to \(L_T\).
\end{proof}

\begin{corollary}[Pure powers]\label{cor:pure}
If \(d\ge3\), \(\HT\ne\varnothing\) and \(w_d(N,K+1)>T\), take
the \(K+2\) distinct integral centres \(I_d+jE_{1d}\),
\(0\le j\le K+1\). Then \(\mathcal B_T\) fails on the span of their
pure powers.
\end{corollary}
\begin{proof}
Each centre has determinant one and the entry in position \((1,d)\)
distinguishes them. Interpolate at just the indicated nodes, extracting
degree \(u\) on polynomials of degree at most \(u\). The resulting
combination still kills the high terms of \eqref{eq:line}. It may
differ from \(B_u\), but on the compressed matrix it is exact by
Lemma~\ref{lem:compression}. Thus its rank exceeds \(T\). The centre
at zero supplies the full-rank outside point. Apply
Theorem~\ref{thm:fixed}.
\end{proof}

\subsection{A finite test for the word count}
\begin{proposition}\label{prop:words}
Take a histogram of \(N\) letters with \(a\) copies of the last letter,
\(c\) copies of the first and \(b_0\) copies of one middle letter.
Assume \(a=c+K\). If some integer \(M_0>0\) satisfies
\[
 a+1\le M_0 b_0,\qquad \min(b_0-1,c)\ge144M_0^2,
\]
then \(w_d(N,K+1)\) is at least the multinomial coefficient of this histogram.
\end{proposition}
\begin{proof}
Move one middle letter to the last letter. For the three selected
counts \((A,B,C)=(a+1,b_0-1,c)\) the factorial product is multiplied
by \((a+1)/b_0\le M_0\). For each \(0\le j<3M_0\), compare the
two triples
\[
 (A+j,B-2j,C+j),\qquad (A-j,B+2j,C-j).
\]
For \(x\ge4s^2\) one has
\((x+s)!(x-s)!\le2(x!)^2\).
For \(s=0\) this is immediate. For \(s>0\), induct up to \(s\)
using the stronger bound
\((x-2i^2)(x+i)!(x-i)!\le x(x!)^2\).
The step follows from
\((x-2(i+1)^2)(x+i+1)\le(x-i)(x-2i^2)\).
Apply the estimate at \(s=j,2j,j\), respectively. The product of
the two factorial ratios is at most eight, so one ratio is at most
three. Choose that triple. The unchanged counts cancel in the ratios.

These \(3M_0\) histograms are distinct by the absolute change in \(C\).
Each contributes at least \(1/(3M_0)\) times the initial multinomial
coefficient, with the required difference \(K+1\). For the counting
lower bound, permute the \(N\) labelled occurrences, then forget the
labels within each letter. A word has at most the product of the
factorials of its counts as many labelings. Summing over the disjoint
histograms proves the bound.
\end{proof}

\section{Uniformity in the threshold}\label{sec:rate}
Put \(\tau_N=(\log T)/N\). First treat sequences with positive
limiting rate. This also gives the count needed for the critical case.
The binary calculation covers zero as well.

\subsection{Two rows}
\begin{lemma}\label{lem:interval}
For \(0\le\tau_N\le t<\log 2\) and all sufficiently large \(N\), there is an
\(m\ge1\) for which the high indices are exactly
\(m,\ldots,\lfloor N/2\rfloor\).
\end{lemma}
\begin{proof}
From the binomial formula,
\[
 (N-i+1)f_i=(N-2i+1)\binom Ni .
\]
Thus \(2^N\le(N+1)^2 f_{\lfloor N/2\rfloor}\), since the central
binomial coefficient is at least \(2^N/(N+1)\). The final index
is high for large \(N\), as \(e^{N(\log 2-t)}\) eventually exceeds
\((N+1)^2\). Also \(f_0=1\le T\). For \(2(i+1)\le N\),
\[
 (i+1)(N-i+1)(f_{i+1}-f_i)
 =\big((N-2i)^2-N-2\big)\binom Ni .
\]
The sign can only change from positive to negative, with a possible
tie. Every index between two high ones is therefore high.
\end{proof}

\subsection{An interior limit for maximizers}
Assume now \(\tau_N\to t\in(0,\log d)\). Use the real score
\[
 S_N(l)=\log(N!)+\Phi(l),\qquad
 \Phi(l)=\sum_{i<j}\log(l_i-l_j)-\sum_i\log(l_i!).
\]
The shifted lists \(l\) are strictly decreasing nonnegative integers
of sum \(N+P_d\). Indeed \(l_i\ge d-i\) and \(l_i-l_j\ge j-i\)
for \(i<j\), so subtraction of the shifts gives a partition.
We first use the test \(S_N(l)>N\tau_N\) directly. When the numbers
in \eqref{eq:hook} are positive integers, this is exactly \(f^\lambda>T\).

\begin{lemma}\label{lem:entropy}
For all sufficiently large \(N\), there exist lists with \(S_N(l)>N\tau_N\).
Among these, maximize \(l_1-l_d\). For every sequence of maximizers,
\(l_i/N\) converges to \(s_i\), where
\[
 s=s(x)=Z(x)^{-1}(1,x,\ldots,x,x^2),\qquad
 Z(x)=1+(d-2)x+x^2
\]
for some \(0<x<1\). Here the middle entry \(x\) occurs \(d-2\) times.
\end{lemma}
\begin{proof}
Put \(\mathcal H(r)=-\sum_i r_i\log r_i\), with \(0\log0=0\).
Along any subsequence with \(l_i/N\to r_i\), the limit is a probability
vector and \(S_N(l)/N\to\mathcal H(r)\). To see this, put
\(E(a)=\log(a!)-a\log a+a\) for positive integers \(a\).
We have \(0\le E(a)\le1+\log a\). For \(a=1\) this is direct.
For \(a\ge1\) the increment \(1-a\log((a+1)/a)\) is between zero
and \(\log((a+1)/a)\), by applying \(\log z\le z-1\) at the ratio
and its reciprocal. Thus if \(a/N\to v\) with \(0\le a\le N+P_d\),
\[
 \frac{\log(a!)-a\log N}{N}\longrightarrow v\log v-v,
\]
including \(v=0\) by continuity and the direct value at \(a=0\).
Every pair difference is between \(1\) and \(N+P_d\).
The residual term \(-P_d\log N/N\) from the sum of the shifts also
tends to zero. This gives the score limit.

Round a decreasing probability vector \(r\) by taking
\(\lfloor Nr_i\rfloor\) and placing the remaining boxes in the first row.
The resulting shifted lists have normalized limit \(r\). If
\(\mathcal H(r)>t\), they are eventually eligible. In particular
the uniform vector proves existence. The set of candidates at each
size is finite.

Take the largest \(x\in[0,1]\) with \(\mathcal H(s(x))=t\).
Continuity and the endpoint values \(0,\log d\) give \(0<x<1\),
and \(\mathcal H(s(y))>t\) for \(x<y\le1\). The normalized
maximizers eventually lie in \([0,2]^d\). For any accumulation point
\(r\), the score limit gives \(\mathcal H(r)\ge t\). For each fixed
\(y>x\) with \(y\le1\), comparison with the rounded \(s(y)\)
gives \(r_1-r_d\ge s_1(y)-s_d(y)\). Let \(y\downarrow x\).
If \(r\ne s(x)\), the strict entropy inequality yields
\[
 \mathcal H(r)<-\sum_i r_i\log s_i(x)
 =\log Z(x)-(1-r_1+r_d)\log x
 \le\mathcal H(s(x))=t .
\]
For the strict inequality apply \(\log z\le z-1\) to \(s_i/r_i\)
when \(r_i>0\), with equality only at one. When \(r_i=0\) the
corresponding bound is strict since \(s_i>0\). This contradiction
gives a unique accumulation point and hence convergence.
\end{proof}

\subsection{Spacing at fixed width}\label{sec:shape}
The numerical comparison \eqref{eq:spacing} allows arbitrarily slow
divergence of the smallest gap if the endpoint gaps grow linearly.
This is where we refine the choice of maximizer.

\begin{proposition}\label{prop:spacing}
Let \(d\ge3\) be fixed. For each sufficiently large \(N\), let \(l\) maximize \(\Phi(l)\)
among strictly decreasing nonnegative integer lists of the specified
sum and endpoint difference. Suppose all entries tend to infinity,
as do the differences of each endpoint from every other entry
in absolute value. Then \(l_i-l_j\to\infty\) for all \(i<j\).
\end{proposition}
\begin{proof}
If a difference fails to diverge, choose such a pair \(i<j\) with
\(j-i\) largest. Both indices are interior. Infinitely often
\(l_i-l_j\le C_0\) for some positive integer \(C_0\). The maximal
index separation implies that along these occurrences all gaps
\(l_k-l_i\) for \(k<i\) and \(l_j-l_k\) for \(k>j\) tend to infinity.
For instance, subtract the bounded gap \(l_i-l_j\) from the
divergent gap \(l_k-l_j\) when \(k<i\).
Put \(D_0=(P_d+1)(C_0+2)\). Choose an occurrence with all these outer
gaps at least \(D_0+1\) and \(l_j\ge D_0(C_0+1)\).
Increase \(l_i\) by one and decrease \(l_j\) by one. This preserves
the constraints. The pair \(i,j\) gains at least \(2/(C_0+2)\) in
logarithm. Each decreasing pair loses at most \(1/D_0\), and
the factorial cost is
\(\log((l_i+1)/l_j)\le(C_0+1)/l_j\le1/D_0\).
The total possible loss is at most \((P_d+1)/D_0\), strictly smaller
than the gain. This contradicts maximality.
\end{proof}

\begin{proposition}\label{prop:certificate}
For \(d\ge3\), choose a width maximizer as in Lemma~\ref{lem:entropy}
and, among the ties, one maximizing \(S_N\). For all sufficiently
large \(N\), its partition satisfies \eqref{eq:gap},
\eqref{eq:spacing} and \(w_d(N,K+1)>T\), with \(K=\lambda_1-\lambda_d\).
\end{proposition}
\begin{proof}
Any list at this sum and width of larger score would also be eligible.
Thus Proposition~\ref{prop:spacing} applies by Lemma~\ref{lem:entropy}.
Choose a fixed \(D>1\) so large that
\(8P_d\log D/(D-1)\) is smaller than every positive difference
\(s_1-s_i\) and \(s_j-s_d\). With
\(R=4(N+d)P_d\log D/(D-1)\), the endpoint differences eventually
exceed \(2R\), and every pair difference eventually exceeds \(D\).
This proves \eqref{eq:spacing}. Also \(M/N\to0\) and
\(K/N\to s_1-s_d>0\). Thus \(d^2M\le K\) eventually, which implies
\eqref{eq:gap} since \(F=K-M\).

Use \(a=\lambda_1\), \(b_0=\lambda_2\), \(c=\lambda_d\) in
Proposition~\ref{prop:words}, leaving the other middle counts
in row order. This exchanges the endpoint counts only. Letter \(d\)
receives \(\lambda_1\) occurrences and letter \(1\) receives
\(\lambda_d\).
Take an integer \(M_0>s_1/s_2\). Both numerical inequalities there
hold eventually, by positivity of the limits and the strict choice
of \(M_0\). The multinomial coefficient is at least \(\exp S_N(l)\).
Indeed, for each \(i\),
\[
 \prod_{j>i}(l_i-l_j)\le
 \prod_{h=0}^{d-i-1}(l_i-h)=\frac{l_i!}{\lambda_i!},
\]
since \(l_j\ge d-j\). Multiplying proves the comparison.
Now \(\exp S_N(l)>e^{N\tau_N}=T\), as required.
\end{proof}

\subsection{The endpoint of zero rate}
It matters which columns are freed. At zero limiting rate, free only
the \(A=\lambda_1-\lambda_2\) columns of height one. Use all the
other proper columns in the common flag.

\begin{lemma}\label{lem:zero}
Suppose \(\tau_N=(\log T)/N\to0\) with \(d\ge3\) fixed.
For all large \(N\), any high partition of maximum width gives a
supported list of this kind satisfying \eqref{eq:gap}.
\end{lemma}
\begin{proof}
The uniform probability vector still proves nonemptiness. A decreasing
probability vector arbitrarily close to \((1,0,\ldots,0)\) with
positive entropy gives rounded high shapes. Thus maximum width
divided by \(N\) tends to one. In particular \(A/N\to1\) and
\(M/N=(\lambda_2-\lambda_d)/N\to0\), giving \eqref{eq:gap}.

Now every sequence of low shapes has normalized shifted rows
converging to \((1,0,\ldots,0)\), since the score limit forces
zero entropy at every accumulation point. In particular for every
low list \(m\), eventually \(m_1\ge e^{2P_d}m_2\).
If such a list were obtained from \(l\) by the one-box rule,
it would move \(q=l_1-m_1\) boxes out of the first row and increase
all other rows weakly. For \(q>0\) the log factorial gain is at least
\(q\log(m_1/m_2)\), comparing each removed factor with each added
one. Each pair difference changes by at most \(2q\) and stays at
least one. Hence its logarithmic loss is at most \(2q\) by
\(\log z\le z-1\). Summing gives \(S_N(m)\ge S_N(l)\), impossible.
The case \(q=0\) gives the same contradiction by equality.
\end{proof}

\begin{proof}[Proof of the uniform assertions of Theorem~\ref{thm:rate}]
In two rows the proof of Lemma~\ref{lem:interval} works uniformly
with any fixed upper rate below \(\log 2\).
In higher dimension a sequence of failures for unbounded lengths
would have a subsequence with \(\tau_N\) converging in
\([0,\log d-\varepsilon]\). At a positive limit apply
Proposition~\ref{prop:certificate} and Corollary~\ref{cor:positive},
and at zero apply Lemma~\ref{lem:zero}. Each supplies the needed
finite list, independently of \(b\), so Theorem~\ref{thm:cutoff}
contradicts failure of separation. Theorem~\ref{thm:mix} gives
the other direction at a single point.
\end{proof}

\section{The first exceptional configurations}\label{sec:critical}
For this section take \(S=K+2,\ r\ge2,\ K<N\). Until the last
paragraph we use finite hypotheses. Suppose a list with
\(A\ge1\) free linear factors, \(B\) free factors of height \(d-1\),
\(C\) full columns and \(M\) shared factors is supported and satisfies
\eqref{eq:gap} even with one fewer free factor. For \(d=2\) count
linear factors only once. By Lemma~\ref{lem:duality}, a nonzero
intersection is equivalent to a nonzero relation on the prescribed
jets of \(\mathcal P_T\). First we force a line. A full column
then forces a common row space. In dimension at least three we
will use a second high shape to exclude a semisimple direction.

\begin{lemma}[Reduction to a pencil]\label{lem:pencil}
A nonzero relation forces collinearity, lives on the one-variable
jets on that line and is unique up to scale. When \(C>0\) the
centres also have the same row space.
\end{lemma}
\begin{proof}
Write the relation as a tuple \((y_i)\) of local functionals.
Take a linear form \(\ell\) vanishing at two or more points.
Remove one free linear factor from the list. Products for the
shorter list, multiplied by \(\ell\), belong to \(\mathcal P_T\)
by expanding \(\ell\) in coordinate forms. Lower each length by
one where \(\ell\) vanishes, dropping any zero requests. The new
sum is at most \(K\), so the interpolation argument with the shorter
list makes \(y_i(\ell\,\cdot)=0\) individually at each point.

A point off the hyperplane would therefore have \(y_i=0\) since
\(\ell\) is locally invertible there. All other functionals would
then vanish by Theorem~\ref{thm:cutoff}. Hence the points lie on
every hyperplane through any given two of them, so they lie on a line.
The ideal of that line is generated by its linear equations. Each
\(y_i\) thus depends only on the one-variable jet. If its top
coefficient were zero, dropping one unit of length at that point
would make the relation zero. This shows uniqueness and nonvanishing
of every top coefficient.

Finally let \(C>0\) and suppose two row spaces differ. There is a vector in the
kernel at one point with nonzero image at the other. Complete this
image to a basis and lift the remaining basis vectors. The resulting
maximal minor is zero at the first point and invertible at the
second. Prescribe the other factors by the same interpolation
argument, dropping one request at the first point. Multiplication
by the \(C\)-th power of this minor shows that the component at
the second point is zero, a contradiction.
\end{proof}

For the following parametrization assume the collinear centres
have a common row space. Lemma~\ref{lem:pencil} guarantees this
for a nonzero relation when \(C>0\). Fix any node \(X_0\).
A second node has a representative \(PX_0\) for some rational
square \(P\). Choose \(\delta\in\QQ\) so that
\((P-\delta I)X_0\) represents none of the finitely many nodes.
With \(R=P-\delta I\) the pencil has representatives
\[
 Z(z)=(I+zR)X_0,\qquad Z(0)=X_0 .
\]
Here \(R\) is nonscalar and all node parameters are rational and
finite. A right inverse of \(X_0\) allows arbitrary column choices
on \(I+zR\).
A relation is impossible if the restricted system contains
\begin{equation}\label{eq:interval}
 g(z)\,\QQ[z]_{\le K+1}\qquad\text{with } g(0)\ne0.
\end{equation}
Indeed Hermite interpolation of degree \(K+1=S-1\) permits a
polynomial vanishing to the full requested orders at the other
nodes, with just the top coefficient nonzero at zero. This argument
requires no condition on \(g\) at the other nodes.

\begin{lemma}[Increasing the interval]\label{lem:intervalgrow}
Suppose the products selected so far span a space containing
\(g\QQ[z]_{\le m}\), \(g(0)\ne0\). Let the next factor space consist
of polynomials of degree at most \(h\le m+1\).
If it contains \(p,zr\) with \(p(0)r(0)\ne0\), the new span contains
\(gr\QQ[z]_{\le m+1}\). If it also contains \(z^2t\) with \(t(0)\ne0\),
the new span contains \(gt\QQ[z]_{\le m+2}\).
\end{lemma}
\begin{proof}
Suppress \(g\). The positive powers multiplying \(r\) are immediate.
For the constant use
\(p(0)r=rp-((p-p(0))/z)\,zr\).
For the second statement, powers \(z^jt\) for \(2\le j\le m+2\)
are immediate. For \(a=p,zr\) use
\[
 (a_0+a_1 z)t=ta-\frac{a-a_0-a_1 z}{z^2}\,z^2t,
 \qquad a_i=[z^i]a .
\]
The two linear polynomials span \(1,z\), and all multipliers on the
right have degree at most \(m\).
\end{proof}

\begin{proposition}[Excluding other directions]\label{prop:direction}
Assume \(d\ge3,\ A\ge d-2,\ B,C>0\), and for \(d\ge4\) suppose
the shared list contains a column of height two. Assume also that
another supported list has \(C-1\) full columns and only shared
proper columns. Then a nonzero relation forces a rank-one
square-zero shear as in Theorem~\ref{thm:rate}.
\end{proposition}
\begin{proof}
The free linear factors supply all powers up to \(A\), since \(I,R\)
are independent. Choose a row \(x\) with \(x,xR\) independent.
Choose \(v\) with \(xv=0,\ xRv=1\) and complete \(x\) to a row basis
of the annihilator of \(v\). At any height \(h<d\), take dual columns
for its prefix. They give a determinant with constant term one.
Replacing the first column by \(v\) gives a simple zero with
coefficient one, by expansion in that column. Hence every proper
column after the \(A\) linear ones increases the interval by one
in Lemma~\ref{lem:intervalgrow}. A single two-step increase would
give \eqref{eq:interval}, since the full determinant has constant
term one.

If \(I,R,R^2\) are independent, a free column of height \(d-1\)
gives such an increase. Its space contains the cofactors of \(I+zR\).
Writing the determinant as \(1+d_1z+d_2z^2+\cdots\), the first
three adjugate coefficients are
\[
 I,\qquad d_1 I-R,\qquad d_2 I-d_1 R+R^2 ,
\]
by multiplication. Linear combinations of their entries can thus
realize orders zero, one and two, contradicting the relation.

Now \(R^2\) is in the span of \(I,R\). Right multiplication by \(R\)
on rows has an invariant plane spanned by \(x,xR\). For a functional
\(l\) taking values \(0,1\) there, the common kernel of \(l(y)\)
and \(l(yR)\) is an invariant complement. If the action there is
nonscalar, choose \(y\) in it with \(y,yR\) independent. Then
\(x,y,xR,yR\) are independent. In the preceding flag construction
take \(v\) dual to \(xR\) among these rows and start the flag with
\(x,y\). At height two the columns dual to \(xR,yR\) give the minor
\(z^2\). This again gives the forbidden increase. In dimension three
the complement is a line, so this case is empty.

The action on the complement is therefore scalar, say \(\alpha\).
Since the complement is nonzero, \(\alpha\) is a root of the
quadratic satisfied on the plane. Hence \(H=R-\alpha I\) has rank
one. Passing from \(z\) to \(w=z/(1+\alpha z)\) gives the pencil
\(I+wH\) projectively. The denominator is nonzero at every node
by its full rank.

Suppose \(H^2\ne0\). Write \(H=ab^\top\),
\(\rho=b^\top a\ne0\) and \(J=1+\rho w\).
Each proper minor has degree at most one, so the flag construction
above gives both \(1,w\) in every height. Each full column can give
\(J\). The principal list thus gives \(J^C w^j\), \(0\le j\le K\),
and the second list gives \(J^{C-1}\). The polynomials
\(1,J,Jw,\ldots,Jw^K\) span all degrees through \(K+1\) by their
distinct degrees. This contradicts \eqref{eq:interval} in the new
coordinate. Hence \(H^2=0\).
\end{proof}

\begin{proposition}[Rank on a shear]\label{prop:shearrank}
Suppose \(\HT\ne\varnothing\), with width \(K\) as in \eqref{eq:hook}.
For centres on the shear in Theorem~\ref{thm:rate} at total length
\(K+2\), under the finite hypotheses at the start of this section
the intersection has dimension one. Its nonzero elements have rank,
with \(u=K+1\),
\begin{equation}\label{eq:shearrank}
 \mathcal R_{d,N}(u)=
 \sum_{n=u}^N\binom Nn(d-2)^{N-n}
 \sum_{j=0}^{\lfloor(n-u)/2\rfloor}
 (n-2j-u+1)\left(\binom nj-\binom n{j-1}\right).
\end{equation}
\end{proposition}
\begin{proof}
Write the shear direction as \(R=UE_{1d}U^{-1}\) over \(\QQ\).
Take a basis of its kernel starting with a generator of its image,
then append a preimage of that generator. The nodes on
\((I+zR)X_0\) have lengths summing to \(u+1\). Let \(\Psi\)
extract the coefficient of \(z^u\) in their Hermite interpolant of
degree at most \(u\). It kills every polynomial of degree at most
\(K\) and takes value one on \(z^u\).

First work with square word matrices. Modulo their low-rank span,
\eqref{eq:line} expresses \(P(z)\) as a polynomial of degree at most
\(K\). This is a polynomial identity since it holds at every rational
\(z\). All terms with arbitrary coefficient functions have disappeared
before taking jets. Thus \(V=\Psi(P)\) belongs to the square low-rank
span. The rectangular matrix we need is
\[
 \Psi\bigl(((I+zR)X_0)^{\otimes N}\bigr)
 =\pow U\,V\,(U^{-1}X_0)^{\otimes N}.
\]
The left side belongs to \(W\) by Taylor expansion at the nodes,
since rescaling representatives preserves each jet space. On the
right, the outer factors preserve invariance and cannot increase
the rank of any summand, giving membership in \(L_T\). The left
factor is invertible and the right factor has a right inverse,
so this matrix has rank \(\rk V\).

Write \(B_j=[z^j]P(z)\).
From \(P(z)P(w)=P(z+w)\),
\(B_jB_k=\binom{j+k}j B_{j+k}\), interpreting out-of-range indices
as zero. The product identity gives
\(\Psi(P)=B_u(I+\sum_{j=1}^{N-u}\Psi(z^{u+j}) B_j/\binom{u+j}j)\).
The sum added to \(I\) is nilpotent, so the right factor is
invertible and the rank is \(\rk B_u\).

Fixing the positions and values of the middle letters gives
\(\binom Nn(d-2)^{N-n}\) summands with \(n\) active positions.
On the binary block of index \(j\), the coefficient of \(z^u\)
in the shear acts on \(\operatorname{Sym}^{n-2j}\) by sending the
basis vector with \(a\) last letters to that with \(a-u\), multiplied
by \(\binom au\), for \(a\ge u\), and to zero otherwise. This gives
\eqref{eq:shearrank}, which is positive from \(n=N,j=0\).
Uniqueness follows from Lemma~\ref{lem:pencil}.
\end{proof}

\begin{proof}[Proof of the critical assertion of Theorem~\ref{thm:rate}]
Choose the maximizer of Proposition~\ref{prop:certificate}.
The lengths \(A,B,C\) grow linearly, \(M=o(N)\), \(K<N\), and the
gap condition still holds after deleting one free linear factor.
For \(d\ge4\) there are columns of height two because
\(l_2-l_3\to\infty\).
The second supported list is supplied by
\[
 \mu=\lambda-2e_1+3e_2-e_d.
\]
All gaps diverge, so this is eventually a partition, and the
Vandermonde ratio in \eqref{eq:hook} tends to one. The factorial
ratio is
\[
 \frac{l_1(l_1-1)l_d}{(l_2+1)(l_2+2)(l_2+3)}
 \longrightarrow\frac1x>1.
\]
Thus \(\mu\) is high. Take all its proper columns on one flag.
Proposition~\ref{prop:direction} forces the shear, and
Proposition~\ref{prop:shearrank} gives the converse.
By Lemma~\ref{lem:compression} and Proposition~\ref{prop:certificate}
the rank is greater than \(T\). The full-rank outside point is
available at each centre, so Theorem~\ref{thm:fixed} proves the
remaining equivalence.
\end{proof}

\begin{corollary}\label{cor:ratepure}
In the positive limiting-rate regime of Theorem~\ref{thm:rate},
for \(d\ge3\) and all sufficiently large \(N\), the least number
of projectively distinct pure powers with unbounded loss on their
span is \(K+2\). The minimizing configurations are precisely those
on the displayed shear lines.
\end{corollary}
\begin{proof}
Take all lengths equal to one. Such a line exists, for example
\((I_d+z E_{1d})[I_d\ 0]\) at distinct integer values of \(z\).
\end{proof}

\section{Finite results for two rows}\label{sec:binary}
The binary system can miss the central indices at finite \(N\).
Even when it includes them, a nonzero relation on several jets
need not force unbounded loss.

\paragraph{Testing rectangular matrices with square blocks.}
For \(2m\le N\), put \(K=N-2m\). Fix a \(b\times2\) matrix
\(V\) and write \(D(M)=\det(MV)^m\). We use only the square
binary blocks of Section~\ref{sec:two}, including the substitution
formula there for every rational \(2\times2\) matrix. Write
\(E^i_{ab}\) for the assembled matrix units in block \(i\), indexed
from \(0\) to \(N-2i\). Assembly is injective by the rank formula
and surjective onto the square invariant matrices since its image
contains all powers. Substitution respects multiplication on the
tuples representing powers. Every assembled matrix is a linear
combination of powers. By injectivity the same combination of
their tuples gives the original tuple. Hence the assembled units
obey the matrix unit rules. Their diagonal sum
is the identity. With \(D_t=\operatorname{diag}(1,t)\) we have
\[
 D_t^{\otimes N} E^i_{ab}=t^{i+a} E^i_{ab}.
\]

Let \(p=D\prod_{\nu=1}^K\ell_\nu\) for arbitrary linear forms,
and use the orbit pairing to write \(\phi(\pow M)=p(M)\). For
invariant square \(Z\) and invariant rectangular \(Y\),
\begin{equation}\label{eq:divtest}
 t^m\mid \phi(ZD_t^{\otimes N}Y)\quad\text{in }\QQ[t].
\end{equation}
Indeed it suffices by bilinearity to take \(Z=\pow U,\ Y=\pow M\).
Then \(\det(UD_tMV)=t\det(U)\det(MV)\).
For \(i<m\), substitute \(E^i_{a0}\) and \(E^i_{0a}Y\)
for \(Z,Y\) in \eqref{eq:divtest}. The result
\(t^i\phi(E^i_{aa}Y)\) is divisible by \(t^m\), so its coefficient
vanishes.

Now let \(\rk Y\le T\). For \(f_i>T\), the square invariant matrix
\(YY^\top\) has zero block \(i\) by the rank formula.
Hence \(E^i_{aa}YY^\top=0\). Multiplying on the right by
\((E^i_{aa})^\top\) and taking the trace gives a zero sum of
squares, so \(E^i_{aa}Y=0\). This proves \(p\in\mathcal P_T\)
whenever every \(i\ge m\) up to the centre is high, and in
particular gives a second proof of Lemma~\ref{lem:binarytests}.

For a shorter high interval, take \(p=Du^{K-j}v^j\) with \(u,v\)
linear forms on the first and second rows respectively. The weight
\(w=m+j\) gives
\(\phi(D_t^{\otimes N}Y)=t^w\phi(Y)\), again by checking powers.
Apply this at \(t=2\) to \(E^i_{aa}Y\). A nonzero value requires
\(i+a=w\), hence \(i\le\min(w,N-w)\). It therefore suffices that
all indices from \(m\) through \(m+\min(j,K-j)\) be high.

\begin{theorem}[The effective order]\label{thm:binary}
Let \(d=2\) and \(\HT\ne\varnothing\). The high indices form an
interval \(m,\ldots,r_0\). Put \(c_0=r_0-m+1\) and \(K=N-2m\).
For every full-row-rank rational centre,
\[
 \mathcal B_T(J_k(X))\quad\Longleftrightarrow\quad
 k\le K_{\rm eff}:=\min(K,2c_0-1).
\]
The intersection is zero throughout this range.
\end{theorem}
\begin{proof}
The difference formula of Lemma~\ref{lem:interval} gives the interval.
First suppose \(k\le K\) and \(k<2c_0\). Represent an element of
\(J_k(X)\cap L_T\) by a local functional \(y\) of order at most
\(k\). Let \(D\) be the \(m\)-th power of a maximal minor and let
\(u,v\) be linear forms from the first and second row respectively,
each normalized to take value one at the centre. For \(0\le j\le K\),
\[
 y(Du^{K-j}v^j)=\sum_{i=0}^k\binom ji y(Du^{K-i}(v-u)^i).
\]
Indeed \(v-u\) vanishes at the centre. This is a polynomial in \(j\)
of degree at most \(k\). For \(j<c_0\) or \(K-j<c_0\) the last
index needed in the square block argument is at most \(r_0\).
The product thus belongs to \(\mathcal P_T\) and the value vanishes.
These ranges either cover the interval or give \(2c_0\) distinct
zeros. Thus all the displayed values vanish.

Rescaling permits arbitrary nonzero values at the centre. To allow
a form vanishing there, add a parameter times a form nonzero there
and use the polynomial identity in the parameter. The binomial
theorem now gives \(y(Dw^K)=0\) for every linear form \(w\).
Polarization gives all products of \(K\) linear factors.
Lemma~\ref{lem:triangular} forces \(y=0\).

At order zero the separation just proved puts the full-rank
power of the centre outside \(L_T\). At \(K+1\) the obstruction
of Proposition~\ref{prop:two} transfers by Lemma~\ref{lem:transport}.
For an earlier obstruction suppose \(2c_0\le K\).
At \(I_2\) the product of matrices in \(J_i,J_j\) belongs to
\(J_{i+j}\). Indeed take the coefficient of \(x^i z^{i+j}\) in
the tensor power of \((I+zxD)(I+zE)\). For fixed \(x\) the order in
the increment from the identity is at most \(i+j\), by expansion
in labelled placements. Interpolate in \(x\) and use linearity,
also for the lower orders.

Write \(D_0,D_1,E,F\) for the first-order actions of the two diagonal
units, the upper and the lower off-diagonal units. The operator
\[
 L=D_0D_1-EF+D_0
\]
lies in \(J_2(I_2)\) and acts on the block of index \(i\) by
\(i(N-i+1)\). In fact on the basis vector with \(j\) second letters
in the symmetric power of degree \(s=N-2i\), the diagonal weights
are \(i+s-j,i+j\), and \(EF\) has eigenvalue \((s-j)(j+1)\).
The eigenvalues of \(L\) strictly increase up to the central index.
Hence
\[
 \prod_{i=m}^{r_0}\bigl(L-i(N-i+1)I\bigr)
\]
lies in \(J_{2c_0}(I_2)\cap L_T\) and has rank at least
\((K+3)f_{m-1}>T\), using the block at \(m-1\) and
Proposition~\ref{prop:two}. Transfer by Lemma~\ref{lem:transport}
and apply Theorem~\ref{thm:fixed}.
\end{proof}

For comparison with the full binary Schur algebra, Doty and
Giaquinto \cite[Theorems~2.1--2.3]{DG} give a presentation and
truncated bases. Here the number of retained indices directly
limits the first detectable order. For \(N=6,T=5\) the dimensions
are \(1,5,9,5\), so \(K=2\) and \(K_{\rm eff}=1\).

\begin{theorem}[Several binary centres]\label{thm:binaryline}
Let \(d=2\). Suppose that the high indices are exactly
\(m,\ldots,\lfloor N/2\rfloor\). Put \(K=N-2m\) and assume
\(K\ge1,\ r\ge2,\ S=K+2\).
Then \(W\cap L_T\ne0\) exactly for collinear centres with a common
row space. Equivalently \([X_i]=[(I+z_iR)X_0]\) for a full-rank
\(X_0\), a nonscalar rational \(R\) and distinct rational \(z_i\).
In that case the intersection is a line. Its nonzero
elements have rank at most
\begin{equation}\label{eq:binaryrank}
 R_{\rm sh}=2\sum_{i=0}^{m-1}\binom Ni ,
\end{equation}
attained on shear lines. Boundedness fails exactly when the actual
rank exceeds \(T\).
\end{theorem}
\begin{proof}
The calculation using \eqref{eq:divtest} supports the list of
\(m\) full and \(K\) free linear factors. Since \(f_0=1\le T\)
we have \(m>0\), so Lemma~\ref{lem:pencil} gives necessity and the
dimension bound.
Indeed a second point on a common-row-space line has the form
\(PX_0\). Choose a direction \(R=P-\delta I\) avoiding the finitely
many nodes at infinity. Conversely full rank in this parametrization
forces equality of the row spaces. On this pencil set
\(J(z)=\det(I+zR)\). Restrict a functional annihilating \(L_T\)
to the powers on the pencil. Every block of \(I+zR\) with \(i<m\)
is assembled from units of rank at most \(T\), which remain of
rank at most \(T\) after multiplication by \(\pow{X_0}\).
For \(i\ge m\), the remaining entries are multiples of \(J^i\)
times polynomials of degree at most \(N-2i\) by the substitution
formula. The restriction therefore lies in \(J^m\QQ[z]_{\le K}\).
Conversely these polynomials are all obtained
by the supported list and the independence of \(I,R\). Multiplication
by \(J^m\) is locally invertible at all nodes. Thus the univariate
system has a single relation by Hermite interpolation. This relation
is nonzero on the matrix of powers because products of \(N\)
linear forms span all polynomials of degree at most \(N\) on the
line and \(K+1\le N\). The criterion now follows from
Theorem~\ref{thm:fixed}.

For a repeated eigenvalue of \(R\), subtract it projectively as
in Proposition~\ref{prop:direction}. The resulting nonscalar
square-zero matrix gives the shear. For \(d=2\) all positions use
the two active letters, so only \(n=N\) contributes in
\eqref{eq:shearrank}. This gives \(\sum_{i<m}2(m-i)f_i=R_{\rm sh}\) by telescoping.

For distinct eigenvalues pass to a splitting field, where the pencil
is projectively \(\operatorname{diag}(1,z)\) with nonzero finite
parameters. Invertible changes of rows and columns and scalar
extension preserve the rank of the relation matrix. The multiset
\(\mathcal Z\) lists the resulting parameters with multiplicities
\(s_i\). The moment functional \(\Psi\) annihilates
\(z^m,\ldots,z^{N-m}\). Its two adjacent moments are nonzero, since
any \(K+2\) consecutive powers give an invertible jet map.
Define \(h_j(\mathcal Z)\) by
\(\sum_{j\ge0}h_j(\mathcal Z)w^j=\prod_{a\in\mathcal Z}(1-aw)^{-1}\).
The rank is
\begin{equation}\label{eq:roots}
 \sum_{j=0}^{m-1}\binom N{m-1-j}
 \bigl(\ind_{h_j(\mathcal Z)\ne0}+
       \ind_{h_j(\mathcal Z^{-1})\ne0}\bigr).
\end{equation}
Indeed the moments obey the recurrence with characteristic polynomial
\(\prod_{a\in\mathcal Z}(z-a)\), whose multiples have zero jets.
Starting just beyond the \(K+1\) consecutive zero moments, normalize
the next one to one. The recurrence gives precisely the coefficients
\(h_j(\mathcal Z)\). Reading backwards uses the reciprocal roots,
which gives the other sequence. Each moment of exponent \(i\)
occurs \(\binom Ni\) times on the diagonal. This proves
\eqref{eq:roots}, and dropping both indicators gives
\eqref{eq:binaryrank} as an upper bound.
\end{proof}

At \(N=8,T=2\) one has \(m=1,K=6,R_{\rm sh}=2\).
All configurations with at least two centres and total length
eight give bounded loss. A single jet of order seven gives unbounded
loss by Theorem~\ref{thm:binary}.

\section{Integral bounds and exact valuations}\label{sec:arithmetic}
The criterion of Theorem~\ref{thm:fixed} allows a denominator.
We now control it directly and identify the primes at which no loss
occurs. Write \(\operatorname{cont}Y\) for the positive gcd of the
entries of a nonzero integer matrix.

\begin{theorem}[An integral right inverse]\label{thm:integral}
Let \(X\) be integral of full row rank, and suppose \(XR=\delta I_d\)
with \(R\) integral and \(\delta>0\).
Use a supported list as in Theorem~\ref{thm:cutoff}, with the
support available in \(b+d\) columns. For \(k\le K\), every nonzero
integer matrix \(Y\in J_k(X)\) lies outside \(L_T\) and satisfies
\begin{equation}\label{eq:chain}
 \operatorname{cont}Y\ \mid\ F_T(Y)\ \mid\ G_T(Y)\
 \mid\ \delta^N\operatorname{cont}Y.
\end{equation}
In particular \(Q_T(Y)\mid\delta^N\), and at primes not dividing
\(\delta\) all three valuations coincide. If \(X\) has an integer
right inverse then \(G_T(Y)=F_T(Y)=\operatorname{cont}Y\).
One can take \(\delta\) equal to the largest Smith invariant factor.
\end{theorem}
\begin{proof}
Set \(U=[R\ \ \delta I_b-RX]\) and \(V=[X^\top\ \ I_b]^\top\).
Then \(XU=\delta P,\ UV=\delta I_b\). The argument of
Lemma~\ref{lem:transport} sends \(Y\) to \(Y'=Y\pow U\) in
\(J_k(P)\), since rescaling a centre does not change the jet.
This gives the outside assertion by Theorem~\ref{thm:cutoff}.

Use the one-point triangular tests at \(P\). All the row and column
choices in Lemma~\ref{lem:flags} are integral and every leading
coefficient is one. The tests therefore correspond to integral
forms by the orbit pairing. Pulled back by right multiplication by
\(\pow U\), they still vanish on \(L_T\) and are integral.
Hence their values at \(Y'\) are multiples of \(G_T(Y)\).
Write \(Y'\) using Lemma~\ref{lem:chart}. Descend through the
degrees as in Lemma~\ref{lem:triangular}, now modulo \(G_T(Y)\).
At each step the higher terms have integral coefficients, so the
functional on every monomial, and hence each entry of \(Y'\), is a
multiple of \(G_T(Y)\). Multiply by \(\pow V\) to obtain the last
divisibility. Approximation by zero gives the first, and
Lemma~\ref{lem:local} the second. In Smith coordinates a denominator
for the right inverse must clear each diagonal factor and their
least common multiple suffices. For completeness, one can pass
from an arbitrary diagonalization to a divisibility chain by choosing
lexicographically least absolute diagonal entries. If two nonzero
entries \(a,b\) in that order satisfy \(a\nmid b\), put
\(g=\gcd(a,b)>0\), \(a=gx,\ b=gy\) and choose \(xu+yv=1\).
Then
\[
 \begin{pmatrix}a&0\\0&b\end{pmatrix}
 =\begin{pmatrix}x&-v\\y&u\end{pmatrix}
 \begin{pmatrix}g&0\\0&gxy\end{pmatrix}
 \begin{pmatrix}ux&vy\\-1&1\end{pmatrix}.
\]
Both outer matrices are unimodular and \(g<|a|\), a contradiction.
The absolute value of the final factor therefore equals the least
common multiple, simultaneously at every prime.
\end{proof}

\begin{theorem}[Two order statistics]\label{thm:smith}
Suppose \(\HT\ne\varnothing\) and \(X\) is an integral full-row-rank
matrix. At a prime \(p\) write its Smith valuations as
\(\alpha_1\le\cdots\le\alpha_d\). List the \(d^N\) numbers
\(\sum_{j=1}^N\alpha_{w_j}\), for all words \(w\), in increasing
order with repetitions, as \(a_{(1)},\ldots,a_{(d^N)}\). Then
\begin{equation}\label{eq:smith}
 v_p(F_T(\pow X))=a_{(T+1)},\qquad
 v_p(G_T(\pow X))=\min_{\lambda\in\HT}\sum_{i=1}^d\lambda_i\alpha_i .
\end{equation}
\end{theorem}
\begin{proof}
Integer changes of basis have inverse integer changes, and tensoring
preserves invariance and both systems of tests. Equivalently, choose
a basis for the image lattice in Smith form and lift it through \(X\).
This factors \(X\) into a unimodular matrix, a square diagonal and
an integral rectangular matrix with an integer right inverse.
Multiplication by the last matrix and by its right inverse transports
the congruences and pulls back the integral forms in both directions.
Thus we can work with the square diagonal \(D\), ordered at the
chosen prime.

Modulo \(p^j\) retain the words of weight less than \(j\).
In every approximation the corresponding square submatrix, after
dividing each row by the power of \(p\) associated with its word,
is integral and diagonal invertible modulo \(p\). Its size is a
lower bound for rank. Keeping these diagonal entries and zeroing the
rest attains the bound. This truncation preserves invariance because
weight is constant on position orbits. This proves the first equality.

Restrict an integral equation to powers of the formal diagonal
\(\operatorname{diag}(z_1,\ldots,z_d)\). By the orbit pairing this
gives an integer polynomial. By \eqref{eq:cauchy} it is a rational
combination of the prescribed high products. In every minor of
height \(h\), a nonzero monomial on the diagonal uses \(h\)
distinct variables, by alternation. Its weight is at least
\(\alpha_1+\cdots+\alpha_h\). Thus every surviving monomial has
weight at least the minimum in \eqref{eq:smith}. Denominators in
the rational expansion do not affect the support, and the resulting
coefficients are integral. The product of leading minors for a
minimizing shape is itself integral and has exactly that valuation
on \(D\), proving equality.
\end{proof}

The following consequence gives both moduli at once, without
factoring the common base.

\begin{corollary}[Smith factors with a common base]\label{cor:powers}
Suppose \(\HT\ne\varnothing\). Fix integers
\(0\le\beta_1\le\cdots\le\beta_d\).
Let \(r\) be the \((T+1)\)-st smallest word weight
\(\sum_{j=1}^N\beta_{w_j}\), counted with multiplicities, and put
\(g=\min_{\lambda\in\HT}\beta\cdot\lambda\).
Then \(r\le g\). For all positive integers \(c,m\), every \(b\ge d\)
and every integral \(d\times b\) matrix \(X\) with Smith factors
\(c m^{\beta_1},\ldots,c m^{\beta_d}\),
\[
 F_T(\pow X)=c^N m^r,\qquad
 G_T(\pow X)=c^N m^g,\qquad
 Q_T(\pow X)=m^{g-r}.
\]
\end{corollary}
\begin{proof}
Apply \eqref{eq:smith} at \(p=2\) to the diagonal with entries
\(2^{\beta_i}\). This shows that both exponents are well defined,
and divisibility of \(G_T\) by \(F_T\) gives \(r\le g\).
For general \(c,m\) the listed factors form a divisibility chain.
At every prime \(p\) both word weights and partition costs undergo
the same change \(x\mapsto N v_p(c)+v_p(m)x\).
This nondecreasing map takes the order statistic and minimum to
the new order statistic and minimum, even when \(p\nmid m\)
and all new values coincide. Equation~\eqref{eq:smith} gives the
first two identities at every prime. Division gives the last,
also for \(m=1\).
\end{proof}

\subsection{Three phenomena at length ten}\label{sec:example}
For \(d=3,N=10,T=75\) the high shapes, with a trailing zero
retained, are as follows. The dimensions come from \eqref{eq:hook}.
\[
\begin{array}{c|rrrrrrrr}
\lambda&721&640&631&622&541&532&442&433\\ \hline
f^\lambda&160&90&315&225&288&450&252&210\\
\lambda_1-\lambda_3&6&6&5&4&4&3&2&1
\end{array}
\]
The high set consists of \(640\) together with all shapes satisfying
\(\lambda_1\le7,\ \lambda_3\ge1\).
Shape \(721\) gives \(A=5,B=C=1,M=0\). Every final shape in
\eqref{eq:pieri} satisfies the two inequalities, so the list is
supported. The one-centre bound at the identity is equality with
content through order six and fails to be bounded at order seven.
Shape \(640\) supplies the second list in
Proposition~\ref{prop:direction}. The rank in \eqref{eq:shearrank}
is \(120+90+110+22=342\). Thus the two lines of
Example~\ref{ex:first} have evaluation ranks seven and eight by
Lemma~\ref{lem:duality}. Indeed the dilation direction has
distinct eigenvalues \(0\) and \(1\), whereas a scalar shift of
a square-zero matrix has only one.

For \(\beta=(0,1,1)\) the word weights \(0,1,2\) have counts
\(1,20,180\). The longest first row among the high shapes has
length seven, so \(r=2\) and \(g=3\). By Corollary~\ref{cor:powers},
Smith factors \(c,cm,cm\) give \(F_T(\pow X)=c^{10}m^2\),
\(G_T(\pow X)=c^{10}m^3\) and \(Q_T(\pow X)=m\).
In particular \(X=\operatorname{diag}(1,p^a,p^a)\), \(a\ge1\),
gives \(p^{2a},p^{3a},p^a\), respectively. Already at order zero
a uniform bound over the centres can fail.

\section{The logarithmic correction}\label{sec:cost}
We now fix \(0<t<\log d\) and \(T=\lfloor e^{Nt}\rfloor\).
In contrast to maximizing the dimension itself under a bound on
the number of rows, as in the problem of Askey and Regev
\cite{AR}, we minimize a linear cost subject to a lower bound on
dimension. Here \(s\) denotes a probability vector.

\begin{theorem}[Cost of a high shape]\label{thm:cost}
Let \(c_1<c_2\le\cdots\le c_d\) be fixed real costs.
There is a unique \(\theta>0\) for which
\[
 s_i=\frac{e^{-\theta c_i}}{\sum_j e^{-\theta c_j}},
 \qquad \mathcal H(s)=t.
\]
Write \(E=\#\{i<j:c_i=c_j\}\), \(\beta=(d-1+E)/2\). Then
\begin{equation}\label{eq:cost}
 \min_{\lambda\in\HT}c\cdot\lambda
 = N c\cdot s + \frac{\beta}{\theta}\log N + O(1).
\end{equation}
Uniformly over all minimizers, \(\lambda_i=Ns_i+O(\sqrt N)\).
For \(i<j\) with equal costs the gap \(\lambda_i-\lambda_j\) lies
between two positive multiples of \(\sqrt N\). The constants depend
only on \(d,c,t\).
\end{theorem}
\begin{proof}
Normalize the weights \(x^{c_i-c_1}\) for \(0\le x\le1\), using
weight one at the first index. The entropy is continuous with endpoint
values zero and \(\log d\). Set \(\theta=-\log x\) at a solution.
For any other positive probability vector \(r\) of entropy \(t\),
strict cross-entropy and the affine formula for \(\log s_i\) give
\[
 t<-\sum_i r_i\log s_i=t+\theta c\cdot(r-s).
\]
Two distinct solutions would each strictly minimize the same cost
against the other. The ratio \(s_2/s_1\) then determines \(\theta\).

Use shifted rows \(l_i\) throughout. Put
\[
 \xi_i=\frac{l_i+1-Ns_i}{\sqrt N},\quad
 a_{ij}=\begin{cases}\sqrt N&s_i=s_j,\\ N&s_i\ne s_j,\end{cases}
 \qquad g_{ij}=\frac{l_i-l_j}{a_{ij}} .
\]
For \(y=Ns>0\), where \(s\) here denotes one component, set
\[
 R(n,s)=\log(n!)-(n+\tfrac12)\log y+y .
\]
We record explicitly the bounds that keep the estimate valid also
at the boundary of the simplex. For integers \(n\ge0\) with \(n+1\le 2N\), taking
\(x=n+1,\ \xi=(x-y)/\sqrt N\), one has
\begin{equation}\label{eq:rem}
 \xi^2/8-1/s\le R(n,s)\le 2+2\xi^2/s .
\end{equation}
Indeed \(0\le\log(x!)-(x+1/2)\log x+x\le1\) for positive integers
\(x\) by Stirling's bounds. Subtracting \(\log x\) leaves
\(D(x,y)-\tfrac12\log(x/y)\) plus this bounded remainder, where
\(D=x\log(x/y)-x+y\). Applying \(\log z\le z-1\) at
\(\sqrt{y/x}\) and \(x/y\) gives
\((\sqrt x-\sqrt y)^2\le D\le(x-y)^2/y\).
Use \((\sqrt x+\sqrt y)^2\le8N,\ x/y\le2/s\) for the lower bound.
For the upper bound \(y\le2(\sqrt x-\sqrt y)^2+2x\) implies
\(\log(y/x)\le2D+1\) since \(x\ge1\). This proves \eqref{eq:rem}.

Write \(L=\theta(c\cdot\lambda-Nc\cdot s)-\beta\log N\).
Substituting in the hook formula gives
\begin{equation}\label{eq:centered}
 \log f^\lambda-Nt
 =L+\sum_{i<j}\log g_{ij}-\sum_i R(l_i,s_i)+O(1).
\end{equation}
The bounded term is the Stirling remainder for \(N\) minus
\(\sum_i(d-i+1/2)\log s_i\). Indeed the numerator contributes
\((P_d-E/2)\log N\) from the scales, and the factorial terms
contribute \(-(P_d+(d-1)/2)\log N\).

Let \(V=\sum_i\xi_i^2\), \(D_0=16(P_d+1)\).
For large \(N\), all \(l_i+1\le2N\). Then \(g_{ij}\le V+2\),
using \(g_{ij}=\xi_i-\xi_j\) on ties and \(g_{ij}\le2\) otherwise.
In particular
\(b_{ij}=\log D_0+V/D_0-\log g_{ij}\ge0\) by the logarithm inequality.
For every high shape, integrality gives \(\log f^\lambda>Nt\).
Equations \eqref{eq:rem} and \eqref{eq:centered} thus yield
\begin{equation}\label{eq:energy}
 V/16+\sum_{i<j}b_{ij}\le L+O(1).
\end{equation}

To match this bound choose
\(v_i=\sum_{j:s_j=s_i}(j-i)\).
On each tied group the entries sum to zero and strictly decrease.
Let \(w=(e_d-e_1)/(\log s_1-\log s_d)\). Round down the coordinates
of
\[
 Ns+\sqrt N\,v+(\beta\log N+C_0)w
\]
and put the remainder needed for sum \(N+P_d\) in the first
coordinate. The rounding errors are bounded in terms of \(d\).
For every fixed \(C_0\) the resulting list is eventually strictly
decreasing and positive. We have \(\xi_i\to v_i\), and \(g_{ij}\)
tends to \(v_i-v_j\) on ties and \(s_i-s_j\) otherwise. All these
gap limits are positive. Moreover \(L=C_0+O(1)\) since
\(c\cdot v=0\) and \(\theta c\cdot w=1\). The lower bound in
\eqref{eq:centered} is therefore \(C_0-O(1)\) with the constant
independent of \(C_0\), allowing the starting length to depend on it.
Fix \(C_0\) sufficiently large. The candidate is high, so every
minimizer has \(L\) bounded above. Equation~\eqref{eq:energy}
bounds \(L\) below and bounds \(V\) and each \(b_{ij}\) above.
Thus every normalized gap is bounded away from zero. Subtracting
the fixed row shifts proves the assertions.
\end{proof}

\begin{corollary}\label{cor:width}
For the \(x\) of Lemma~\ref{lem:entropy}, in every \(d\ge2\),
\[
 K=N\frac{1-x^2}{1+(d-2)x+x^2}
   -\frac{d^2-3d+4}{4\log(1/x)}\log N+O(1).
\]
Every maximizing shape has all its middle row gaps of order
\(\sqrt N\).
\end{corollary}
\begin{proof}
Take \(c=(-1,0,\ldots,0,1)\), for which \(\theta=\log(1/x)\)
and \(E=\binom{d-2}2\). Apply Theorem~\ref{thm:cost}.
\end{proof}

\begin{theorem}[Dependence on the centre]\label{thm:height}
Put \(q=d-1\). There is \(0<\rho<1\) such that
\[
 -(1-\rho)\log(1-\rho)-\rho\log\rho+\rho\log q=t,\qquad
 \theta_0=\log\frac{q(1-\rho)}{\rho}>0 .
\]
For all sufficiently large \(N\), the set \(\HT\) is nonempty
and there is an integer \(e_N\ge0\) such that for all positive
integers \(c,m\), every \(b\ge d\) and all integral \(d\times b\)
matrices \(X\) with Smith factors \(c,cm,\ldots,cm\),
\[
 Q_T(\pow X)=m^{e_N}.
\]
In particular, for every prime \(p\) and every integer \(a\ge1\),
\(X=\operatorname{diag}(1,p^a,\ldots,p^a)\) gives
\(Q_T(\pow X)=p^{a e_N}\). Moreover,
\[
 e_N=\frac{(d-2)(d+1)}{4\theta_0}\log N+O(1).
\]
For \(d\ge3\) and each sufficiently large \(N\), no bound holds
uniformly over integral centres \(X\) with \(\operatorname{cont}X=1\),
even at order zero.
\end{theorem}
\begin{proof}
Use \((0,1,\ldots,1)\) both as the cost vector in Theorem~\ref{thm:cost}
and as the Smith exponents in Corollary~\ref{cor:powers}.
The Gibbs law is \((1-\rho,\rho/q,\ldots,\rho/q)\).
There are \((d-1)(d-2)/2\) equal-cost pairs, so the scalar \(\beta\)
in \eqref{eq:cost} is \(d(d-1)/4\).
The theorem gives high shapes for all sufficiently large \(N\).
With \(r,g\) from the corollary, \(e_N=g-r\) works simultaneously
for every \(c,m,X\), and
\[
 g=\min_{\lambda\in\HT}(N-\lambda_1)
 =N\rho+\frac{d(d-1)}{4\theta_0}\log N+O(1).
\]
The exponent \(r\) is the least \(j\) with
\(\sum_{i=0}^j\binom Ni q^i>T\). For \(j=N\rho+O(\log N)\)
the term ratio going backwards is at most \(j/(q(N-j+1))\),
which tends to \(e^{-\theta_0}<1\). The sum is between the final term
and a fixed multiple of it. By \eqref{eq:rem} for the two counts
\(j,N-j\) its logarithm is
\(Nt+\theta_0(j-N\rho)-\tfrac12\log N+O(1)\).
Round \(N\rho+\log N/(2\theta_0)\) with a fixed positive or negative
shift. For each fixed shift, eventually \(|j-N\rho|+1\le\sqrt N\).
Thus \eqref{eq:rem} gives the same error bound for all shifts,
though the starting length may depend on the shift.
Taking sufficiently large shifts of both signs brackets
the first crossing within \(O(1)\). Subtracting gives the formula.
For \(d\ge3\) the exponent \(e_N\) is eventually positive, so taking
\(c=1\) and varying \(m=2^a\) proves the last assertion. For two rows the logarithmic coefficient vanishes.
\end{proof}

\section{Scope and formalization}\label{sec:scope}
The bound in Theorem~\ref{thm:rate} allows every allocation of
positive lengths with total at most \(K+1\).
Its classification concerns total length \(K+2\) with at least two
centres in the stated positive-rate regime. We make no classification
for larger totals. Theorem~\ref{thm:height} concerns a different
quantifier, varying the centre while fixing the length.

\paragraph{Checked statements.}
The entry point \texttt{OsculatingCongruences.lean} uses Lean
4.35.0 and mathlib at revision \texttt{56a005855ea1}. All names
below are relative to \texttt{OsculatingCongruences}.
The general criterion \texttt{Descent.criterion}, the polarizations
in \texttt{Polarization}, the jet duality in \texttt{Jet.Multi}
and the numerical optimizations in \texttt{Jet.Cost} require no
representation inputs. The direct binary construction
\texttt{Binary.realization} proves the assembly, ranks, invariance
and substitution formulas at every length. The binary expansion \eqref{eq:line} follows in
\texttt{Binary.Line.line\_of\_width} for any threshold and
any \(K\) bounding all high widths.
The enlarged rectangular blocks and \eqref{eq:probe} are constructed in
\texttt{Two.Pieri.realization}. The consequences include
\texttt{Binary.uniform}, \texttt{Binary.finite\_cutoff} and
\texttt{Binary.critical\_line}. The alternative argument by
\eqref{eq:divtest} is independent of the rectangular construction.

\paragraph{Rational modules in all dimensions.}
The theorem \texttt{Schur.spechtTheorem} constructs a family of rational
modules with the properties needed for the word spaces in
Section~\ref{sec:inputs}. The output alphabet determines the list of blocks.
Fix the output dimension \(d\). In the rational word space \(M_d\), take
\(H_w\) to be the space on which every invertible upper triangular
\(U\) acts by \(\chi_w(U)\). It is stable under permutations of positions.
Diagonal matrices show that each word in the support of a vector
in \(H_w\) has letter counts \(w\). Give a word the cost
\(\sum_i(i-1)w_i\).

The invariant square matrices are spanned by \(\pow{(LU)}\)
with \(L,U\) invertible lower and upper triangular, respectively
(\texttt{Schur.Word.triangular\_span}). Indeed, begin with the powers
from the orbit pairing in Section~\ref{sec:inputs}. Eliminate one column
at a time, retaining the lower triangular factor on the left.
If a pivot vanishes, vary only that entry of the remaining matrix.
Every linear equation on the products after this step holds at
all nonzero pivot values, hence at zero by polynomiality.
Consequently an invariant matrix applied to \(v\in H_w\)
can only produce words of at least the original cost. Swapping
two letters shows that \(w\) must be weakly decreasing if \(v\ne0\).

For \(v\in H_w\), \(u\in H_z\) and any invariant \(Q\),
\[
 \langle u,Qv\rangle=c_{Q,w,z}\langle u,v\rangle .
\]
For a triangular product move \(L\) to the other side by transposition.
The two characters give the scalar, and linearity suffices.
Any equivariant map between the spaces extends to an invariant
matrix by averaging an extension over permutations of positions.
The pairing therefore makes every endomorphism commuting with
the permutations scalar and every intertwiner between distinct
weights zero. An averaged projection onto any invariant subspace
gives simplicity. The commutant identities persist over \(\mathbb C\)
by applying rational linear functionals to the coefficients.
If an \(S_N\)-intertwiner \(F:H_\lambda\to M_d\) satisfies
\(\pow U F=\chi_w(U)F\) for every invertible upper triangular \(U\),
its image lies in \(H_w\), so \(F\ne0\) implies \(w=\lambda\).

To see that evaluation spans \(M_d\), suppose a nonzero \(v\)
is orthogonal to every image. Among nonzero coordinates of \(Qv\)
for all invariant \(Q\), choose one of least cost and project onto
its letter counts. Absorb this invariant projection into \(Q\).
An upper triangular matrix acts on \(Qv\) by the diagonal character,
since all off-diagonal terms would have smaller cost. Thus \(Qv\)
belongs to a highest-weight space. Restricting \(Q^\top\) to that
space gives an intertwiner and
\(\langle v,Q^\top Qv\rangle>0\), a contradiction.
For injectivity choose a basis of intertwiners for each shape.
The coordinate functionals extend to the ambient matrix space
and are represented by trace pairings. Averaging the representing
maps in the reverse direction preserves these pairings. By
Schur's lemma, after scaling by the dimension of the simple module,
their compositions with the chosen maps are identity or zero
according to whether the indices agree. This gives a left inverse.
For an invariant matrix \(Y:M_b\to M_d\), each equivariant output
projection \(P:M_d\to H_\lambda\) gives an intertwiner
\(PY:M_b\to H_\lambda\). Expand each \(PY\) in a basis of
\(\operatorname{Hom}_{S_N}(M_b,H_\lambda)\). Summing after composition
with the corresponding output inclusions recovers \(Y\) without
decomposing \(M_b\), even when \(b>d\).

\paragraph{Dimensions by restriction.}
For a partition \(\lambda\), tensor the alternating tensors on
the first \(h\) letters for its columns of height \(h\).
Each factor transforms by a leading determinant and has a word
of coefficient one, giving \(H_\lambda\ne0\).
For \(N>0\), filter \(H_\lambda\) by allowing the first letter to be
at most \(j\). Read the coefficient of that letter \(j\), leaving
a tensor of degree \(N-1\). Its transformation law under \(U\)
loses one factor \(U_{jj}\), and the kernel is the preceding
stage. The image is zero unless row \(j\) has a removable box.
Otherwise place a column of height \(j\) first and permute its
positions to put letter \(j\) first in a word of nonzero coefficient.
The image is then nonzero, hence all of \(H_{\lambda-e_j}\) by
simplicity under the remaining permutations.
This proves the branching recurrence \texttt{Schur.Word.branching}.

For \(\Delta(l)=\prod_{i<j}(l_i-l_j)\), the identity
\[
 \sum_j l_j\Delta(l-e_j)=
 \left(\sum_j l_j-\binom d2\right)\Delta(l)
\]
follows by writing the Vandermonde determinant at \(-l_i\)
in the monic basis \(p_k(x)=x(x+1)\cdots(x+k-1)\) for \(0\le k<d\).
In each determinant term use
\(l_jp_k(1-l_j)=(l_j-k)p_k(-l_j)\).
The degrees in a term sum to \(\binom d2\).
For the shifted rows in \eqref{eq:hook} the multiplier is \(N\),
and a nonremovable row contributes zero by a collision or a zero
factor. Clearing factorials thus gives the same recurrence
for \eqref{eq:hook}, with initial value one at the empty diagram.
This is \texttt{Schur.Frobenius.formula}.

\paragraph{Applications.}
From these facts Lean constructs the rectangular projections and
inclusions, proves the rank formula, and identifies the flag-product
spaces with the individual coefficient spaces. It deduces the
exterior multiplication rule by induction on row indices and
constructs the square factors for \eqref{eq:line} when \(d\ge3\). In
\texttt{Schur.SpechtTheorem} the resulting theorems include
\texttt{obstruction}, \texttt{uniform}, \texttt{varying} and
\texttt{fixed}. In the same namespace \texttt{uniform\_integral},
\texttt{smith}, \texttt{gap} and \texttt{no\_bound} give the
integral bound, the valuations and the prime-power case.
The consequences for a common base, including arbitrary rectangular
centres with the indicated Smith factors, are
\texttt{smith\_powers}, \texttt{powers\_ten} and \texttt{gap\_powers}.
The arithmetic applications use the same proved decomposition
also for \(d=2\). The construction of a common Smith
diagonal in \texttt{Arithmetic.chain\_exists} is independent of
the representation theory.

\paragraph{Project reference.}
\url{https://github.com/ixixi/osculating-space-congruences}

\paragraph{Acknowledgments and use of AI.}
ChatGPT provided suggestions for extensions, arguments and computational
checks during revision.
OpenAI Codex was used to develop proofs from research notes, write the
Lean formalization, run checks, prepare the manuscript and inspect the
typeset pages.

\end{document}